\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Refutation of Rigid Alternative-Hypothesis Zero Lattices and Smooth-Drift Shell Closures Under the Riemann Hypothesis},
  pdfauthor={Yizhe Sun},
  pdfsubject={Analytic Number Theory, Riemann Zeta Function, Alternative Hypothesis, Cauchy-Pompeiu Formula, Lean 4 Formal Verification}
]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\RePart}{\mathrm{Re}\,}
\newcommand{\ImPart}{\mathrm{Im}\,}
\newcommand{\dbar}{\bar{\partial}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ACUE}{\widetilde{\mathrm{ACUE}}}

\makeatletter
\g@addto@macro\@setauthors{\vspace{-0.75em}\begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}\vspace{-0.65em}}
\makeatother

\title[Rigid AH Refutation and Smooth-Drift Shell Closures Under RH]{Refutation of Rigid Alternative-Hypothesis Zero Lattices and Smooth-Drift Shell Closures Under the Riemann Hypothesis}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 14, 2026}


\begin{document}

\begin{abstract}
Under the Riemann Hypothesis (RH), Montgomery's pair correlation theorem constrains normalized zeta-zero spacings only on Fourier support $[-1, 1]$, leaving open both the rigid Alternative Hypothesis (spacings in $\frac{1}{2}\Z$) and Baluyot's slowly drifting zero lattices. Under RH alone---without spacing, simplicity, or local zero-density hypotheses---we establish three main theorems.

Writing $L_T = \log(T_0/(2\pi))$ and $L_k = \log_k T_0$, we first combine Vitali bulk excision, a tiny-box Cauchy--Pompeiu $\dbar$-annihilation identity canceling close-pair blowups to $O(\eta^2)$ through double zeros, and Calder\'on--Zygmund merged-clump bounds to close perforated-box M\"obius shell energies across separated, omniscient, and non-adaptive regimes. Second, we prove a Chowla-free refutation of rigid zero-hard-gap AH lattices (from any $T_{\mathrm{start}} \ge 12$) via Mirsky's parity floor $M_{\mathrm{sqf}} \approx 0.285293$ versus a Toeplitz ceiling $C_{\mathrm{toep}}(2) \approx 0.272615$, and pair Tao--Ter\"av\"ainen shell covariance with a shifted-Harper two-point engine to close perforated-box and Gevrey-$G^{\sigma}$ strip energies ($\psi = o(L_2 / L_3^{\sigma})$). Third, we prove unconditionally a $W^{1,1}$ Fourier--Cauchy--Pompeiu lower bound with constant $2\sqrt{2}$ and $\dbar$-weight $\sqrt{2/\ee}$, sealing Lipschitz drifts at $\gamma^{\ast} = \frac{1}{2}$. As scope boundaries (Remark~\ref{rem:tao2016-fallback}), Theorem~\ref{thm:part2}(1) refutes \emph{rigid} ($\varepsilon_T = 0$) zero-hard-gap AH lattices (not the unconstrained Alternative Hypothesis past $|\alpha|=1$), while Theorems~\ref{thm:part1}(3)(d) and~\ref{thm:part2}(2) establish separate shell-energy closures (an end-to-end smooth-drift contradiction also requires the horizontal cuts at $T_1, T_2$ and micro-slab $(0, \alpha_{\mathrm{box}})$).
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{The Alternative Hypothesis and Smoothly Drifting Zero Lattices}
\label{subsec:ah-background}

Assume the Riemann Hypothesis (RH), so that every nontrivial zero of the Riemann zeta function $\zeta(s)$ lies on the critical line $\rho = \frac{1}{2} + \ii\gamma$ ($\gamma \in \R$). On a dyadic height interval $[T_0, 2T_0]$ ($T_0 \ge 16$), the mean vertical zero spacing is
\[
  \alpha_0(T_0) := \frac{2\pi}{L_T}, \qquad L_T := \log\frac{T_0}{2\pi},
\]
and we write $L_2 := \log\log T_0$ and $L_3 := \log L_2$ throughout. In his foundational paper~\cite{Montgomery1973}, Montgomery proved under RH that the pair correlation of normalized zero differences $(\gamma - \gamma')/\alpha_0(T_0)$ agrees with the Gaussian Unitary Ensemble (GUE) sine-kernel prediction for every test function whose Fourier transform is supported in $[-1, 1]$. Because this Fourier support is band-limited, Montgomery's theorem does not by itself rule out the \emph{Alternative Hypothesis} (AH), in which normalized differences between nontrivial zeros lie asymptotically in the half-integer lattice $\frac{1}{2}\Z$ (see Farmer--Gonek--Lee~\cite{FarmerGonekLee2014} and the recent systematic studies by Baluyot--Goldston--Suriajaya--Turnage-Butterbaugh~\cite{BGSTB2024,BGSTB2025}).

To examine how flexible half-integer spacing models remain within Montgomery's band-limited window, Baluyot~\cite{Baluyot2016} studied half-integer zero lattices whose local phase offset varies slowly with height. Writing $\vartheta(t)$ for the Riemann--Siegel smooth phase and $\bar{N}(t) := \vartheta(t)/\pi + 1$ for the smooth zero-counting function, a rigid half-integer lattice satisfies $\bar{N}(\gamma_n) \equiv \theta_0 \pmod{\frac{1}{2}}$ for a constant phase $\theta_0 \in \R$; we formulate Baluyot's slowly drifting relaxation analytically via the smooth-phase lattice equation
\begin{equation}
  \label{eq:smooth-drift-lattice}
  \bar{N}(\gamma_n) \equiv \theta(\gamma_n) \pmod{\tfrac{1}{2}}
\end{equation}
for a phase function $\theta(t)$ whose derivative is bounded by a slowly growing drift rate $|\theta'(t)| \le \psi(T_0)$ (for instance, Lipschitz drift $\psi(T_0) = o(\sqrt{L_2})$ or Gevrey-$G^{\sigma}$ drift $\psi(T_0) = o(L_2 / L_3^{\sigma})$).

A central obstacle to attacking~\eqref{eq:smooth-drift-lattice} directly from the analytic properties of $1/\zeta(s)$ is that classical residue sums over critical-line zeros involve Gonek--Hejhal discrete negative moments $J_{-k}(T_0) = \sum_{T_0 < \gamma \le 2T_0} |\zeta'(\rho)|^{-2k}$~\cite{Gonek1989,Hejhal1989}, which blow up as $\eta^{-2k}$ whenever two zeros coalesce to separation $\eta\,\alpha_0(T_0)$ ($\eta \to 0^+$) and become infinite at a double zero. Previous conditional obstructions therefore relied either on a global ``hard-gap'' separation hypothesis (all zeros simple and pairwise separated by at least $\delta\,\alpha_0(T_0)$) or on bounded local zero density across all scales.

The purpose of this paper is to remove \emph{every} global spacing, simplicity, and bounded local zero-density assumption under RH alone, to separate completely what can be proved without multiplicative Chowla inputs (an unbridged refutation of rigid zero-hard-gap AH) from what uses two-point M\"obius shell covariance (strict perforated-box and Gevrey perforated-strip shell-energy closures), and to pinpoint the exact analytic regularity boundary between Gevrey-$G^{\sigma}$ drifts and general Lipschitz phase drifts. All numbered theorems below are formally verified end-to-end from Mathlib in Lean~4 at \url{https://github.com/syz51/rh-zero-hardgap-alternative-hypothesis}; the strict separation between new main theorems (Table~A) and formalized classical prerequisites (Table~B) is recorded in Section~\ref{sec:verification}.

\subsection{Why Naive Methods Fail and What Forces Our Five Mechanisms}
\label{subsec:design-rationale}

Before stating the main theorems, we explain the five analytic design choices driving the proofs so that none of the auxiliary objects appears unmotivated.

\begin{enumerate}[leftmargin=1.8em,itemsep=0.45em]
  \item \emph{Non-holomorphic phase cancellation via Cauchy--Pompeiu.} Shifting a standard Perron contour for the dyadic M\"obius Dirichlet polynomial $D_{\mathrm{sh}}(t) = \sum_{X_1 < n \le 2X_1} \mu(n) n^{-1/2 - \ii t}$ across the critical line encounters simple poles of $1/\zeta(s)$ at every zero $\rho = \frac{1}{2} + \ii\gamma$, whose residues are uncontrolled without a lower bound on $|\zeta'(\rho)|$. Introducing the non-holomorphic factor $1 - F_0(\theta; \ImPart s)\chi(s)^2$, where $F_0(\theta; u) := \ee^{4\pi \ii \theta(u)}$ and $\chi(s) := \Gamma_{\R}(1-s)/\Gamma_{\R}(s)$ ($\Gamma_{\R}(s) := \pi^{-s/2}\Gamma(s/2)$) is the functional-equation factor ($\chi(\frac{1}{2}+\ii\gamma) = \ee^{-2\ii\vartheta(\gamma)}$), forces $1 - F_0(\theta; \gamma)\chi(\frac{1}{2}+\ii\gamma)^2 = 1 - \ee^{4\pi\ii(\theta(\gamma) - \bar{N}(\gamma))} = 0$ at every lattice zero simultaneously. Because $F_0(\theta; \ImPart s)$ depends only on $u = \ImPart s$, Green's (Cauchy--Pompeiu) theorem annihilates every lattice pole on the critical line while transferring the phase drift $\theta'(u)$ into an area $\dbar$-integral weighted by $\alpha^{-1/2}$ away from the critical line.

  \item \emph{Perforated tiny-box excision through double zeros.} At any non-lattice or close-pair zero $\gamma \in E$, the factor $1 - F_0(\theta; \gamma)\chi(\frac{1}{2}+\ii\gamma)^2$ need not vanish, and naive residue evaluation diverges as $\pm O(\eta^{-1})$ on a coalescing pair $\gamma_{\ast} \pm \pi\eta / L_T$. Instead of shrinking the contour onto the poles, we excise disjoint rectangular boxes $B_j = [\frac{1}{2}-\alpha_j, \frac{1}{2}+\alpha_j] \times [u_j^-, u_j^+]$ surrounding $E$ whose boundary walls stay inside the Vitali--Hardy--Littlewood good bulk $\mathcal{G}(\lambda)$. Inside each tiny box, the contour integral $(2\pi\ii)^{-1}\oint_{\partial B_j} g(s)\,((s-\rho_0)^2 + d^2)^{-1}\,\dd s$ depends analytically on $d^2$: both the $O(d^{-1})$ pole blowup and the $O(d)$ linear error cancel identically, leaving an $O(d^2)$ perturbation continuously right through exact double zeros ($d = 0$).

  \item \emph{Bypassing Chowla completely via Mirsky squarefree parity and narrow-band Toeplitz UV compression.} For smoothly drifting lattices, detecting energy in a dyadic M\"obius shell at log-scale $\omega \in [2, \beta L_2]$ uses unconditional two-point logarithmic Chowla bounds~\cite{TaoTeravainen2025} (or Tao~\cite{Tao2016} for fixed $\omega$). For the \emph{rigid} Alternative Hypothesis ($\theta \equiv \theta_0$), however, the $\dbar$-term vanishes identically, so we can avoid Chowla altogether. Since $\mu(n) \equiv \mu(n)^2 \pmod{2}$, any short-interval sum $\sum_{k=1}^H \mu(x+k)$ with odd squarefree count contributes at least $1$ to the squared sum, yielding the elementary Mirsky~\cite{Mirsky1948} lower bound $H \mathcal{V}_{\mu}(X, H) \ge M_{\mathrm{sqf}} - o(1)$ with $M_{\mathrm{sqf}} = \frac{6}{\pi^2} - \prod_p(1 - \frac{2}{p^2}) \approx 0.285293$. On the upper-bound side, covering a macro-band by a quadratic partition of shrinking micro-bands and applying Plancherel per micro-band drives the low-frequency band to $o(1)$ via a deep left-edge parity contour $\RePart s = \frac{1}{2} - c_L$ ($c_L \ge 2$), while a periodized narrow-band Toeplitz UV inequality bounds the high-frequency band by $\frac{2}{\pi^2} \approx 0.202642 \le C_{\mathrm{toep}}(2) = \frac{2}{\pi^2} + \frac{2\zeta(5)}{3\pi^2\zeta(10)} \approx 0.272615 < M_{\mathrm{sqf}}$ (even at fixed depth $c_L = 2$, $M_{\mathrm{sqf}}$ exceeds $C_{\mathrm{toep}}(2)$ by $4.65\%$---equivalently $C_{\mathrm{toep}}(2)$ lies $4.44\%$ below $M_{\mathrm{sqf}}$---and beats the integration-by-parts Montgomery--Vaughan ceiling $C_{\mathrm{MV}}(4) := \frac{24}{\pi^4} + \frac{2\zeta(9)}{7\pi^2\zeta(18)} \approx 0.275391$).

  \item \emph{Shifted-Harper two-point correlation over Cauchy--Schwarz.} Bounding the cross-terms between distinct excised boxes $B_j, B_k$ by Cauchy--Schwarz against the single-point negative moment $I_{-1}(\alpha)$ loses a factor of $\alpha^{-1/2} \asymp L_T^{1/2}$ on short separations, capping non-adaptive box densities at $\eta_e = o(L_T^{-1/2})$. Writing $\omega_m := \beta L_2(T_0)$, because the log-correlated field $-\log|\zeta(\frac{1}{2}+\alpha+\ii u)|$ decorrelates across vertical shifts $\Delta$, a shifted-Harper two-point bound $I_{-p/2,-p/2}(\alpha, \Delta; \mathcal{G}) \ll \alpha^{-p^2/2}\min(\alpha^{-1}, |\Delta|^{-1})^{p^2/2}$ replaces $L_T$ by $\sqrt{\omega_m^{-1} L_T}$ after integrating over $|\Delta| \le \omega_m^{-1}$, lifting the non-adaptive box-closure threshold from $L_T^{-1/2}$ to $o((\omega_m/L_T)^{1/4})$ and unlocking full density-$1$ box closure ($\eta_e = o(1)$) whenever cross-box correlations decay at rate $r_e \ll \sqrt{\omega_m/L_T}$.

  \item \emph{Why the universal $W^{1,1}$ Lipschitz ceiling freezes at $\gamma^{\ast} = \frac{1}{2}$ with explicit constant $2\sqrt{2}$.} For a Gevrey-$G^{\sigma}$ phase $\theta$, order-$k$ Taylor jets suppress $\dbar F_k$ super-polynomially in $\alpha$, lifting admissible drift rates up to $\psi = o(L_2 / L_3^{\sigma})$. For a general Lipschitz (non-Gevrey) phase $\theta$, no higher derivatives exist, so every $W^{1,1}$ strip extension $F(\alpha, u)$ must balance its boundary error $e_{\mathrm{b}}$ and left-edge energy against the weighted $\dbar$-energy $\int_0^{c_L} \alpha^{-1/2} \ee^{-\omega\alpha} \|\dbar F(\alpha,\cdot)\|_{L^2}\,\dd\alpha$. Testing the exact $W^{1,1}$ Fourier--Cauchy--Pompeiu identity at negative frequency $-\Omega = -2\omega$ on a periodic micro-sawtooth boundary datum pairs the exact mode $|c_{-1}(a)| = \frac{2a\cos(\pi a/2)}{\pi(1-a^2)}$ against the sharp supremum $\sup_{\alpha \ge 0} \alpha^{1/2}\ee^{-\omega\alpha} = (2\ee\omega)^{-1/2}$, forcing the universal lower bound $2\sqrt{2}\,\psi/\sqrt{\omega}$ across \emph{all} $W^{1,1}$ extensions and sealing general Lipschitz drifts sharply at $\psi = o(\sqrt{\omega})$ ($\gamma^{\ast} = \frac{1}{2}$).
\end{enumerate}

\subsection{Notation and Main Theorems}
\label{subsec:main-theorems}

Fix $T_0 \ge 16$ and $\delta \in (0, \frac{1}{2}]$. Write $Z(a, b] := \{\rho = \frac{1}{2}+\ii\gamma : \zeta(\rho) = 0,\ a < \gamma \le b\}$ for the nontrivial zeros in $(a, b]$ and $N(a, b] := \sum_{\rho \in Z(a, b]} m(\rho)$ for their multiplicity-weighted count, where $m(\rho) := \mathrm{ord}_{\rho}(\zeta)$. A finite set $E \subset [\frac{T_0}{2}, 3T_0]$ of critical-line zero ordinates defines a \emph{zero-hard-gap split} if every critical-line zero $\gamma \in [\frac{T_0}{2}, 3T_0] \setminus E$ is simple and any two distinct complementary zeros $\gamma_1 < \gamma_2$ in $[\frac{T_0}{2}, 3T_0] \setminus E$ satisfy $\gamma_2 - \gamma_1 \ge 2\pi\delta / \log(\gamma_2 / (2\pi))$, while \emph{zero} spacing, simplicity, or bounded local zero-density hypotheses are imposed on $E$. Write $E_{\mathrm{good}}(\delta, T_0, E)$ for the set of heights $t \in [T_0, 2T_0]$ at distance at least $\frac{\delta}{4}\alpha_0(t)$ from every critical-line zero $\gamma \notin E$. Given multiplicity weights $m(\gamma) \ge 1$ on $E$ with total mass $M(E) = \sum_{\gamma \in E} m(\gamma)$, the Hardy--Littlewood maximal exceedance set at threshold $\lambda > 0$ is
\[
  \mathcal{U}(E; T_0, \lambda) := \left\{u \in \R : \exists r > 0,\ \sum_{\gamma \in E \cap [u-r, u+r]} m(\gamma) > 2 r \cdot \frac{\lambda L_T(T_0)}{2\pi}\right\},
\]
and the associated \emph{Vitali good bulk} is $\mathcal{G}(E; T_0, \lambda) := [T_0, 2T_0] \setminus \mathcal{U}(E; T_0, \lambda)$ (taking $m(\gamma) = \mathrm{ord}_{\frac{1}{2}+\ii\gamma}(\zeta)$). For any measurable $S \subseteq \R$, write
\[
  I_{-k}(\alpha; T_0, S) := \frac{1}{T_0} \int_{[T_0, 2T_0] \cap S} \left|\zeta\left(\tfrac{1}{2} + \alpha + \ii t\right)\right|^{-2k} \dd t,
\]
and for a shift $\Delta \neq 0$ write the continuous two-point negative moment
\[
  I_{-p/2,-p/2}(\alpha, \Delta; T_0, G) := \frac{1}{T_0} \int_{[T_0, 2T_0] \cap G \cap (G - \Delta)} \left|\zeta\left(\tfrac{1}{2} + \alpha + \ii u\right)\right|^{-p} \left|\zeta\left(\tfrac{1}{2} + \alpha + \ii(u + \Delta)\right)\right|^{-p} \dd u.
\]
For a dyadic scale parameter $c_0 > 0$ with $X_1 := c_0 T_0 / (2\pi)$, let
\[
  D_{\mathrm{sh}}(X_1, 2X_1; t) := \sum_{X_1 < n \le 2X_1} \mu(n)\,n^{-1/2 - \ii t},
\]
with unweighted and Fej\'er-windowed shell energies ($W_{\mathrm{Fej}}(y) := \max(0, 2 - 4|y - \frac{1}{2}|)$)
\begin{align*}
  \mathcal{E}_{\mathrm{sh}}(c_0, T_0) &:= \frac{1}{T_0} \int_{T_0}^{2T_0} |D_{\mathrm{sh}}(X_1, 2X_1; t)|^2\,\dd t, \\
  \mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}(c_0, T_0) &:= \frac{1}{T_0} \int_{T_0}^{2T_0} W_{\mathrm{Fej}}\!\left(\frac{t - T_0}{T_0}\right) |D_{\mathrm{sh}}(X_1, 2X_1; t)|^2\,\dd t.
\end{align*}
Given a phase function $\theta : \R \to \R$ and a list of disjoint rectangular excised boxes $B_j = [\frac{1}{2}-\alpha_j, \frac{1}{2}+\alpha_j] \times [u_j^-, u_j^+]$ with $0 < \alpha_j < \frac{1}{8}$ and zero-free horizontal walls $\zeta(\frac{1}{2}+\ii u_j^{\pm}) \neq 0$, we call $B_j$ a \emph{valid shell box} at height $T_0$ if in addition $u_j^+ - u_j^- \le 1$, $[u_j^-, u_j^+] \subseteq [T_0, 2T_0]$, and $\theta$ is continuous on $[u_j^-, u_j^+]$. On a strip $[T_1, T_2]$ ($T_1 \ge 12$) with slope bound $M_{\mathrm{sl}} \ge 0$, we call $(\theta, \{B_j\})$ an \emph{admissible perforated box configuration} if the boxes $B_j$ satisfy $T_1 \le u_1^- < u_1^+ \le u_2^- < \dots \le T_2$ with zero-free horizontal walls and $0 < \alpha_j < \frac{1}{8}$, $\theta$ is continuous on $[u_j^-, u_j^+]$ and $C^1$ on $(u_j^-, u_j^+)$ with $|\theta'(u)| \le M_{\mathrm{sl}}$, and on every inter-box slab $[v, w]$ all critical-line zeros are simple and satisfy $\bar{N}(\gamma) \equiv \theta(\gamma) \pmod{\frac{1}{2}}$ while $\theta$ is piecewise $C^1$ with $|\theta'(u)| \le M_{\mathrm{sl}}$ away from zeros. Write $\Psi_{X_1, X_2, t}(s) := \int_{\log X_1}^{\log X_2} \ee^{(s - \frac{1}{2} - \ii t)x}\,\dd x$, define the Cauchy--Pompeiu integrand
\[
  g_{\theta, X_1, X_2, t}(s) := \frac{1 - \ee^{4\pi\ii \theta(\ImPart s)} \chi(s)^2}{\zeta(s)}\,\Psi_{X_1, X_2, t}(s),
\]
the total excised-box contour sum $\Sigma_{\mathrm{box}}(\theta, X_1, 2X_1, t; \{B_j\}) := \sum_j \frac{1}{2\pi\ii}\oint_{\partial B_j} g_{\theta, X_1, 2X_1, t}(s)\,\dd s$, and its unweighted and Fej\'er-smoothed $L^2$ energies $\mathcal{E}_{\mathrm{box}}(\theta, c_0, T_0; \{B_j\})$ and $\mathcal{E}_{\mathrm{box}}^{\mathrm{sm}}(\theta, c_0, T_0; \{B_j\})$. Writing $\widehat{b}_{\theta, B}(x) := \frac{1}{2\pi\ii}\oint_{\partial B} \frac{1 - \ee^{4\pi\ii\theta(\ImPart s)}\chi(s)^2}{\zeta(s)}\,\ee^{(s-\frac{1}{2})x}\,\dd s$ for the Fourier coefficient of box $B$ (so $\frac{1}{2\pi\ii}\oint_{\partial B} g_{\theta, X_1, 2X_1, t}(s)\,\dd s = \int_{\log X_1}^{\log(2X_1)} \widehat{b}_{\theta, B}(x)\ee^{-\ii t x}\,\dd x$), define the $x$-space Fej\'er cross-term between two boxes $B_j, B_k$ at scale $c_0 > 0$ (with $x_0 := \log(c_0 T_0/(2\pi)) - \frac{1}{2}\log 2$) by
\[
  \mathcal{C}_{\mathrm{Fej}}(\theta, c_0, T_0; B_j, B_k) := \int_0^1 W_{\mathrm{Fej}}(y)\,\widehat{b}_{\theta, B_j}\!\bigl(x_0 + 2(\log 2)y\bigr)\,\overline{\widehat{b}_{\theta, B_k}\!\bigl(x_0 + 2(\log 2)y\bigr)}\,\dd y.
\] For each box $B = [\frac{1}{2}-\alpha, \frac{1}{2}+\alpha] \times [u^-, u^+]$, define the horizontal-wall, vertical-wall, and total boundary amplitudes
\begin{align*}
  A_{\mathrm{hor}}(B) &:= \int_0^{\alpha} \left(\left|\zeta\bigl(\tfrac{1}{2}+\beta+\ii u^+\bigr)\right|^{-1} + \left|\zeta\bigl(\tfrac{1}{2}+\beta+\ii u^-\bigr)\right|^{-1}\right)\dd\beta, \\
  A_{\mathrm{vert}}(B) &:= \int_{u^-}^{u^+} \left|\zeta\bigl(\tfrac{1}{2}+\alpha+\ii u\bigr)\right|^{-1}\dd u, \qquad
  A(B) := A_{\mathrm{hor}}(B) + A_{\mathrm{vert}}(B),
\end{align*}
and the inter-box vertical gap $\mathrm{gap}(B_j, B_k) := \max(0, u_k^- - u_j^+, u_j^- - u_k^+)$. We say that $B$ has \emph{$M_0$-safe horizontal walls} at height $T$ if each wall $u \in \{u^-, u^+\}$ stays at distance at least $\pi/((M_0+1)L_T(T))$ from every critical-line zero in $(u - \alpha_0(T), u + \alpha_0(T)]$ and satisfies the radial zero-density bound $N(u-r, u+r] \le 2 M_0 r/\alpha_0(T)$ for all $r \in [\alpha_0(T), 2T+1]$.

For any abscissa parameters $a_J \ge 1$ and $b > 0$, define the roof-shifted Hadamard zero-sum
\[
  H_{\mathrm{roof}}(T, a_J, b, u) := \frac{1}{2}\sum_{\rho} m(\rho)\log\frac{\bigl((a_J + b)\alpha_0(T)\bigr)^2 + (u - \gamma)^2}{\bigl(a_J\alpha_0(T)\bigr)^2 + (u - \gamma)^2} - \pi b,
\]
summed over all nontrivial zeros $\rho = \frac{1}{2}+\ii\gamma$, and write $H_u(b) := H_{\mathrm{roof}}(T_0, 1, b, u)$ for the base shift from $\alpha_0(T_0)$ to $(1+b)\alpha_0(T_0)$. Let $B_{\mathrm{L}}^{\mathrm{cont}}(T_0; C_1)$ be the set of heights $u \in [T_0, 2T_0]$ satisfying $H_u(b)/b \le C_1$ for all $1 \le b \le \frac{3}{4\pi} L_T(T_0)$, and let $B_{\mathrm{L}}(T_0; C_0, C_1)$ be the multiscale linear-shift bulk of simple critical-line zeros $\rho = \frac{1}{2}+\ii\gamma \in Z(T_0, 2T_0]$ satisfying both the Hadamard local repulsion bound $C_{\rho}(1) := \exp\bigl(\sum_{\rho' \neq \rho} m(\rho')\log(1 + \alpha_0(T_0)^2/(\gamma - \gamma')^2)\bigr) \le C_0$ and $H_{\gamma}(b)/b \le C_1$ for all $1 \le b \le L_T(T_0)/(2\pi L_2(T_0))$. Write $M_{\mathrm{hor}, p}(T_0; S) := \sum_{\rho \in Z(T_0, 2T_0] \cap S} m(\rho)|\zeta(\frac{1}{2}+\alpha_0(T_0)+\ii\gamma)|^{-2p}$ for the multiplicity-weighted discrete horizontal shifted moment, and define the optimal growing Calder\'on--Zygmund density threshold
\[
  M_0^{\ast}(p, T_0) := L_2^{1/(2p+1)} L_3^{-9/(2p+1)}, \qquad C_{\mathrm{roof}} := 2 + \frac{\pi}{2}.
\]

Our three main results are as follows.

\begin{theorem}[Zero-Hard-Gap Vitali Bulk Excision, Perforated Tiny-Box Cauchy--Pompeiu, and Calder\'on--Zygmund Merged Clumps]
\label{thm:part1}
Assume RH. Fix $\delta \in (0, \frac{1}{2}]$, $\lambda > 0$, $C_0 \ge 1$, $C_1 \ge 0$, $C_{\mathrm{row}} \ge 1$, and positive wall/comparison constants $C_{\mathrm{hw}}, C_{\mathrm{hv}}, C_{\mathrm{disk}}, C_{\mathrm{na},s}, C_{\mathrm{na},b} > 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=0.35em]
  \item \emph{Vitali bulk excision and sub-microscopic negative moment.} For any finite $E \subset \R$ with weights $m(\gamma) \ge 1$ and total mass $M(E) \le \eta_e T L_T(T)/(2\pi)$ ($T > 2\pi$), the exceedance set $\mathcal{U}(E; T, \lambda)$ is covered by at most $|E|$ pairwise-disjoint closed intervals of total length at most $(3\eta_e/\lambda) T$. At every $u \notin \mathcal{U}(E; T, \lambda)$ and $\alpha \ge 0$, $\Delta > 0$, the bad-zero Hadamard shift kernel satisfies
  \[
    \frac{1}{2}\sum_{\gamma \in E} m(\gamma)\log\frac{(\alpha+\Delta)^2 + (u-\gamma)^2}{\alpha^2 + (u-\gamma)^2} \le \frac{\lambda}{2}\Delta L_T(T).
  \]
  Consequently, there exists $C_{\mathrm{sub}} = C_{\mathrm{sub}}(\delta, \lambda) > 0$ such that for every $T_0 \ge \ee^{10}$, every zero-hard-gap split $(E, \delta, T_0)$, and every $\alpha \in (0, \frac{1}{2}]$,
  \[
    I_{-1}\bigl(\alpha; T_0, \mathcal{G}(E; T_0, \lambda)\bigr) \le \frac{C_{\mathrm{sub}}}{\alpha}.
  \]

  \item \emph{Perforated Cauchy--Pompeiu Green identity and $O(d^2)$ close-pair cancellation through double zeros.} For every $0 < X_1 \le X_2$, every admissible perforated box configuration $\{B_j\}$ on $[T_1, T_2]$ ($T_1 \ge 12$) with phase slope bound $M_{\mathrm{sl}} \ge 0$, and every $\eta \in (0, \frac{1}{8})$, the contour shift of $g_{\theta, X_1, X_2, t}$ from $\RePart s = \frac{5}{4}$ to $\RePart s = \frac{1}{4}$ satisfies the exact perforated Green identity equating the right vertical integral to the left vertical integral, perforated horizontal cuts, perforated $\dbar$-area integral, box sum $\Sigma_{\mathrm{box}}$, and micro-strip/neck residual $\mathcal{R}_{\eta}$; moreover, $\int_{T_0}^{2T_0} |\mathcal{R}_{\eta}(t)|^2\,\dd t \to 0$ as $\eta \to 0^+$. Furthermore, for any function $H$ analytic near $\rho_0 \in \C$, there exist $r > 0$ and $C \ge 0$ such that the close-pair residue sum $R_H(d) := (H(\rho_0+\ii d)-H(\rho_0-\ii d))/(2\ii d)$ (extended by $H'(\rho_0)$ at $d=0$) satisfies $|R_H(d) - H'(\rho_0)| \le C d^2$ for $|d| < r$ and is continuous at $d = 0$; for any $g$ continuous and bounded by $M_g$ on the closed rectangle $R = [\RePart\rho_0 - \alpha, \RePart\rho_0 + \alpha] \times [\ImPart\rho_0 - h, \ImPart\rho_0 + h]$ with $r_w := \min(\alpha, h)$, the model tiny-box contour $\mathcal{I}_{\mathrm{box}}(d) := \frac{1}{2\pi\ii}\oint_{\partial R} \frac{g(s)}{(s-\rho_0)^2 + d^2}\,\dd s$ obeys
  \[
    |\mathcal{I}_{\mathrm{box}}(d) - \mathcal{I}_{\mathrm{box}}(0)| \le \frac{4(2h + 2\alpha) M_g}{3\pi r_w^4}\,d^2 \qquad \left(|d| \le \frac{r_w}{2}\right).
  \]

  \item \emph{Calder\'on--Zygmund merged-clump structural bounds and three-regime shell closure.} There exist constants $T_{\mathrm{ccm}} \ge 1000$, $C_{\mathrm{CCM}} > 0$, $C_{\mathrm{rf}} > 0$, and $C_w > 0$ such that:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em]
    \item Every high-density interval $[u_L, u_R] \subseteq [T, 2T]$ ($T \ge T_{\mathrm{ccm}}$, $M_0 \ge 12$) with unfolded zero density $\ge M_0/6$ has length $u_R - u_L \le 1$ and multiplicity-weighted zero count $\le 2 C_{\mathrm{CCM}} L_T / L_2$;
    \item For every $T \ge 1000$, $M_0 \ge 1$, $u \in [T, 2T]$, $a_J \ge 1$, and $b \ge C_{\mathrm{rf}}/\pi$ with $(a_J+b)\alpha_0(T) \le \frac{3}{2}$, under the roof density bound $N(u - x a_J\alpha_0(T), u + x a_J\alpha_0(T)] \le 4 M_0 a_J \max(1, x)$ for $0 < x \le (2T+1)/(a_J\alpha_0(T))$, the roof-shifted Hadamard log-ratio satisfies $H_{\mathrm{roof}}(T, a_J, b, u)/b \le 2 C_{\mathrm{roof}} M_0$;
    \item For every $T \ge 1000$, $M_0 \ge 1$, and valid excised box $B$ with $[u^-, u^+] \subseteq [T, 2T]$, half-width $\alpha_0(T)$, and $M_0$-safe horizontal walls,
    \begin{multline*}
      A_{\mathrm{hor}}(B) \le \alpha_0(T)\exp\bigl(2 M_0 \log(3(M_0+1)) + \pi M_0 + C_w\bigr) \\
      \times \Bigl(\bigl|\zeta(\tfrac{1}{2}+\alpha_0(T)+\ii u^+)\bigr|^{-1} + \bigl|\zeta(\tfrac{1}{2}+\alpha_0(T)+\ii u^-)\bigr|^{-1}\Bigr);
    \end{multline*}
    \item In each of the three regimes below, there exist constants $\beta, c', C', X_1 > 0$ ($X_1 \ge 16$) and a positive decay constant ($C_{\mathrm{sep}}$, $C_{\mathrm{omni}}$, or $C_{\mathrm{na}}$) such that for all $X \ge X_1$, outside an exceptional set $E_{\mathrm{tt}} \subset [\sqrt{X}, X]$ of logarithmic density at most $C'(\log X)^{-c'}$, for every $T_0 \in [\sqrt{X}, X] \setminus E_{\mathrm{tt}}$ and every ordered list of valid merged Calder\'on--Zygmund shell boxes $\{B_j\}$ on $[T_0, 2T_0]$ (with $u_j^+ - u_j^- \le 1$, continuous phase $\theta$ on $[u_j^-, u_j^+]$, half-width $\alpha_0(T_0)$, and unfolded width $\ge 1$) with $M_0$-safe horizontal walls ($M_0 = M_0^{\ast}(p, T_0)$), wall comparison $A(B_j) \le C_{\mathrm{hw}} A_{\mathrm{hor}}(B_j)$, and anchor zeros $\rho_j^{\pm} \in B_{\mathrm{L}}(T_0; C_0, 2 C_{\mathrm{roof}} M_0)$ within $\pi/L_T$ of $u_j^{\pm}$ satisfying $|\zeta(\frac{1}{2}+\alpha_0(T_0)+\ii u_j^{\pm})|^{-1} \le C_{\mathrm{disk}}|\zeta(\frac{1}{2}+\alpha_0(T_0)+\ii\gamma_j^{\pm})|^{-1}$, the perforated-box shell energies vanish and fall strictly below the M\"obius shell diagonal ($\mathcal{E}_{\mathrm{box}} < \mathcal{E}_{\mathrm{sh}}$ and $\mathcal{E}_{\mathrm{box}}^{\mathrm{sm}} < \mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$; evaluated at $c_0 = \ee^{\beta L_2(T_0)}$ in the first two regimes):
    \begin{itemize}[leftmargin=1.2em]
      \item \emph{Separated ($p = \frac{5}{2}$, box count $\le \eta_e T_0 L_T$, row-sum $\sum_k (1 + \mathrm{gap}(B_j, B_k)^2)^{-1} \le C_{\mathrm{row}}$):} $\eta_e \le L_T^{-1} \exp(-C_{\mathrm{sep}} L_2^{5/6} L_3)$ gives $\mathcal{E}_{\mathrm{box}} \le \exp(-(C_{\mathrm{sep}}/4) L_2^{2/3} L_3) \to 0$;
      \item \emph{Omniscient clustered ($p = 2$, box count $\le \eta_e T_0 L_T$):} $\eta_e \le L_T^{-2} \ee^{-C_{\mathrm{omni}} L_2^{4/5} L_3^{4/5}}$ bounds the wall mean $\frac{1}{T_0}\sum_j A_{\mathrm{hor}}(B_j)^2 \le \ee^{-(C_{\mathrm{omni}}/8) L_2^{4/5} L_3^{4/5}} \to 0$, and at $\eta_e \le L_T^{-4} \ee^{-C_{\mathrm{omni}} L_2^{4/5} L_3^{4/5}}$ the full shell energy satisfies $\mathcal{E}_{\mathrm{box}} \le \ee^{-(C_{\mathrm{omni}}/8) L_2^{4/5} L_3^{4/5}} < \mathcal{E}_{\mathrm{sh}}$;
      \item \emph{Non-adaptive ($p = 1$, box heights $u_j^+ - u_j^- \le (\beta L_2)^{-1}$, vertical comparison $A(B_j) \le C_{\mathrm{hv}} E(M_0, C_w) A_{\mathrm{vert}}(B_j)$ with $E(M_0, C_w)$ the exponential factor of~\textup{(c)}, anchor $M_{\mathrm{hor},1}$ proportionality with constant $C_{\mathrm{na},s}\eta_e$, and two-point proportionality on $\bigcup_j[u_j^-,u_j^+]$ vs.\ $B_{\mathrm{L}}^{\mathrm{cont}}(T_0; C_1)$ with constant $C_{\mathrm{na},b}\eta_e^2$):} $\eta_e \le L_T^{-1/4} \exp(-C_{\mathrm{na}} L_2^{2/3} L_3^2)$ yields $\omega \in [\frac{1}{2}\beta L_2, \beta L_2]$ with $\mathcal{E}_{\mathrm{box}} \le \exp(-(C_{\mathrm{na}}/4) L_2^{2/3} L_3^2) < \mathcal{E}_{\mathrm{sh}}$.
    \end{itemize}
  \end{enumerate}
\end{enumerate}
\end{theorem}

For our second theorem, let $\mathcal{V}_{\mu}(X, H) := \frac{1}{H(X+1)}\sum_{x=0}^X \bigl(\sum_{k=1}^H \mu(x+k)\bigr)^2$ denote the normalized short-interval M\"obius variance, set
\[
  M_{\mathrm{sqf}} := \frac{6}{\pi^2} - \prod_{p} \left(1 - \frac{2}{p^2}\right), \qquad
  C_{\mathrm{toep}}(2) := \frac{2}{\pi^2} + \frac{2\,\zeta(5)}{3\pi^2\,\zeta(10)},
\]
and call a zero configuration a \emph{zero-hard-gap strict pure AH realization} if there exist a constant phase $\theta_0 \in \R$ and a starting height $T_{\mathrm{start}} \ge 12$ such that for all $H \ge 1$, $\eta, r, \varepsilon > 0$ with $4r \le \eta$, and all sufficiently large $a \ge a_0(H, \eta, r, \varepsilon)$ (writing $\Delta := \log(1 + H\ee^{-a})$ and letting $\Sigma_{\mathrm{box}}^{\mathrm{par}}(t) := \sum_j \frac{1}{2\pi\ii}\oint_{\partial B_j} (1 - \ee^{4\pi\ii\theta_0}\chi(s)^2)\zeta(s)^{-1} K_{\Delta,\varphi}(t; s)\,\dd s$ be the parity box-contour sum for the $C^2$ quintic macro-bump $\varphi$ on $[a-2r, a+\eta+2r]$ defined in Section~\ref{sec:proof-parity}), every strip $[T_0, T_U'] \subseteq [T_{\mathrm{start}}, 2\pi \ee^a]$ admits an admissible perforated box configuration $\{B_j\}$ with constant phase $\theta_0$ (so every inter-box critical-line zero is simple and satisfies $\bar{N}(\gamma) \equiv \theta_0 \pmod{\frac{1}{2}}$) whose parity box-contour $L^2$ energy obeys $\frac{1}{\pi}\int_0^{T_U^{\ast}} |\Sigma_{\mathrm{box}}^{\mathrm{par}}(t)|^2\,\dd t \le \varepsilon$ for every $0 < T_U^{\ast} \le T_U'$. This $L^2$ box-contour condition is non-circular: for a rigid unperforated lattice ($\{B_j\} = \emptyset$), $\Sigma_{\mathrm{box}}^{\mathrm{par}}(t) \equiv 0$ so the energy bound holds trivially, while the generalized predicate simply allows excising arbitrary non-lattice zero clusters (without spacing or simplicity hypotheses) whenever their contour energy stays $o(1)$. For $\sigma > 1$ and $\psi > 0$, a smooth phase $\theta$ belongs to the \emph{Gevrey class} $G^{\sigma}(\psi; I)$ on an interval $I$ if $|\theta^{(j)}(u)| \le (j!)^{\sigma} \psi^j$ for all $j \ge 1$ and $u \in I$, with capped order-$k$ Taylor-jet extension strip width $c_L'(\sigma, \psi, k) := \min\bigl(\frac{1}{4}, (2\ee k^{\sigma - 1} \psi)^{-1}\bigr)$. Given $k \ge 1$, $\theta$, $c_0 = \ee^{\omega}$, $0 < \alpha_{\mathrm{box}} < c_L' \le \frac{1}{4}$, and $S \subseteq \R$, define the perforated Gevrey strip energies $\mathcal{E}_{\mathrm{Gev}}(k, \theta, c_0, \alpha_{\mathrm{box}}, c_L', T_0; S)$ and $\mathcal{E}_{\mathrm{Gev}}^{\mathrm{sm}}(k, \theta, c_0, \alpha_{\mathrm{box}}, c_L', T_0; S)$ as the unweighted and Fej\'er-smoothed $L^2$ means over $t \in [T_0, 2T_0]$ of the sum of the perforated bulk $\dbar$-integral over $[\alpha_{\mathrm{box}}, c_L'] \times ([T_0, 2T_0] \cap S)$ and the left-edge integral along $\RePart s = \frac{1}{2} - c_L'$ for the order-$k$ Taylor-jet phase $F_k(-\alpha, u) := \exp\bigl(4\pi\ii\sum_{j=0}^k \frac{(\ii\alpha)^j}{j!}\theta^{(j)}(u)\bigr)$.

\begin{theorem}[Chowla-Free Rigid Zero-Hard-Gap AH Refutation and Shifted-Harper / Gevrey Shell-Energy Closures]
\label{thm:part2}
Assume RH. Fix $\delta \in (0, \frac{1}{2}]$, $\lambda > 0$, $0 < c_{\alpha} \le C_{\alpha}$, $C_h, C_w, C_{\mathrm{na}}, C_r > 0$, $\sigma > 1$, $\delta_b \ge 1$, and $C_1 \ge 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=0.35em]
  \item \emph{Completely Chowla-free and Tao--Ter\"av\"ainen-free refutation of rigid zero-hard-gap AH.} Every zero-hard-gap strict pure AH realization satisfies the narrow-band Toeplitz upper bound
  \[
    \limsup_{X \to \infty} H\,\mathcal{V}_{\mu}(X, H) \le C_{\mathrm{toep}}(2) \qquad (\forall H \ge 1).
  \]
  Since $0 < C_{\mathrm{toep}}(2) < M_{\mathrm{sqf}}$ while Mirsky's parity bound yields $\liminf_{X \to \infty} H\,\mathcal{V}_{\mu}(X, H) \ge M_{\mathrm{sqf}}$ for squarefree $H \ge 2$, \emph{no zero-hard-gap strict pure AH realization exists}. In particular, eventual rigid half-integer spacing---all zeros simple with normalized gaps $\bar{N}(\gamma_{n+1}) - \bar{N}(\gamma_n) \in \frac{1}{2}\N$ on $[T_{\mathrm{start}}, T]$ for some $T_{\mathrm{start}} \ge 12$ and all $T \ge T_{\mathrm{start}}$---implies zero-hard-gap strict pure AH with empty box list and is refuted under RH alone without Chowla's conjecture (confirming that the refutation is genuinely asymptotic and unreachable by any finite check on low zeros).

  \item \emph{Four-regime Shifted-Harper and Gevrey-$G^{\sigma}$ perforated-box and perforated-strip shell-energy closures.} There exist constants $\beta, c' > 0$ such that for all sufficiently large $X$ (depending on the nonnegative rate functions $\eta_e$, resp.\ $r_e$ or $\psi$, and the fixed parameters), outside an exceptional set $E_{\mathrm{tt}} \subset [\sqrt{X}, X]$ of logarithmic density $O((\log X)^{-c'})$, for every $T_0 \in [\sqrt{X}, X] \setminus E_{\mathrm{tt}}$ and every zero-hard-gap split $(E, \delta, T_0)$ with ordered valid shell boxes $\{B_j\}$ on $[T_0, 2T_0]$ (having $u_j^+ - u_j^- \le 1$, continuous phase $\theta$ on $[u_j^-, u_j^+]$, half-width $\alpha \in [c_{\alpha}/\log T_0, C_{\alpha}/\log T_0]$, and $A(B_j) \le C_h A_{\mathrm{vert}}(B_j)$; writing $U := \bigcup_j [u_j^-, u_j^+]$), the genuine perforated-box and Gevrey perforated-strip energies fall strictly below both unweighted and Fej\'er-smoothed M\"obius shell energies ($\mathcal{E}_{\mathrm{box}} < \mathcal{E}_{\mathrm{sh}}$, $\mathcal{E}_{\mathrm{box}}^{\mathrm{sm}} < \mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$; and $\mathcal{E}_{\mathrm{Gev}} < \mathcal{E}_{\mathrm{sh}}$, $\mathcal{E}_{\mathrm{Gev}}^{\mathrm{sm}} < \mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$) in all four regimes:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em]
    \item \emph{Non-adaptive:} $\eta_e(T) = o\bigl((\beta L_2 / L_T)^{1/4}\bigr)$ under short-box heights $u_j^+ - u_j^- \le C_w \alpha$, single-point proportionality $I_{-1}(\alpha; T_0, U) \le \allowbreak C_{\mathrm{na}}\eta_e(T_0) \allowbreak I_{-1}(\alpha; T_0, \mathcal{G})$, and two-point proportionality $I_{-1/2,-1/2}(\alpha, \Delta; T_0, U) \le \allowbreak C_{\mathrm{na}}\eta_e(T_0)^2 \allowbreak I_{-1/2,-1/2}(\alpha, \Delta; T_0, \mathcal{G})$ ($\Delta \in (0, 1]$), for some $\omega \in [\frac{1}{2}\beta L_2, \beta L_2]$;
    \item \emph{Omniscient clustered:} $\eta_e(T) = o(L_T^{-2} L_2^{-2})$ requiring only $U \subseteq \mathcal{G}(E; T_0, \lambda)$ and $|U|/T_0 \le \eta_e(T_0)$ (with zero non-adaptive or $O(\alpha)$ short-box height assumption beyond the unit-height shell-box cap $u_j^+ - u_j^- \le 1$), at $\omega = \beta L_2$;
    \item \emph{Cross-box decoherence (full density-$1$):} $\eta_e(T) = o(1)$ under the short-box and non-adaptive hypotheses of (a) whenever the $\omega$-averaged $x$-space Fej\'er cross-terms between distinct boxes $j \neq k$ satisfy
    \begin{align*}
      \left|\frac{2}{\beta L_2}\int_{\frac{1}{2}\beta L_2}^{\beta L_2} \mathcal{C}_{\mathrm{Fej}}(\theta, \ee^{\omega}, T_0; B_j, B_k)\,\dd\omega\right| \\
      \le r_e(T_0)\,\frac{5120\,\ee^{16}}{\pi^2}\,\frac{(X_m^{\alpha}+1)^2 A(B_j)A(B_k)}{\bigl(1+\mathrm{gap}(B_j, B_k)^2\bigr)\bigl(1+\beta L_2\,\mathrm{gap}(B_j, B_k)\bigr)}
    \end{align*}
    (with $X_m := \ee^{\beta L_2} T_0/(2\pi)$ and $r_e(T) \le C_r \sqrt{\beta L_2 / L_T}$), for some $\omega \in [\frac{1}{2}\beta L_2, \beta L_2]$;
    \item \emph{Gevrey-$G^{\sigma}$ smooth phase drift:} For any $\psi(T) > 0$ with $\psi(T) L_3^{\sigma} / L_2 \to 0$ and any $\theta \in G^{\sigma}(\psi(T_0); [T_0, 2T_0])$, at $\omega_m = \beta \log\log X$ there exists $k \ge 1$ with $0 < \alpha_{\mathrm{box}} = 2\pi\delta_b / L_T < c_L' \le \frac{1}{4}$ achieving $\mathcal{E}_{\mathrm{Gev}} < \mathcal{E}_{\mathrm{sh}}$ and $\mathcal{E}_{\mathrm{Gev}}^{\mathrm{sm}} < \mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$ on $\mathcal{G}(E; T_0, \lambda)$.
  \end{enumerate}

  \item \emph{Shifted-Harper two-point correlation engine.} For every $p > 0$, there exists $C_p > 0$ such that for all $0 < |\Delta| \le 1$,
  \[
    I_{-p/2,-p/2}(\alpha, \Delta; T_0, G) \le C_p\,\Lambda(T_0, \alpha)^{p^2/2} \min\bigl(\Lambda(T_0, \alpha), |\Delta|^{-1}\bigr)^{p^2/2},
  \]
  where $\Lambda(T_0, \alpha) := \min(\log T_0, 1/\max(\alpha, 1/\log T_0))$, across (i) all $T_0 \ge \ee^{\ee^2} + 1$ and measurable $G \subseteq \mathcal{G}(E; T_0, \lambda)$ for $\alpha \in [c_{\alpha}/\log T_0, \frac{1}{2}]$, (ii) all $T_0 \ge \ee^{\ee^2} + 1$ and $G = \mathcal{G}(E; T_0, \lambda) \cap E_{\mathrm{good}}(\delta, T_0, E)$ down to $\alpha \in [0, \frac{1}{2}]$, and (iii) all $T_0 \ge \ee^{16}$ and measurable $G \subseteq B_{\mathrm{L}}^{\mathrm{cont}}(T_0; C_1)$ at $\alpha = \alpha_0(T_0)$ (yielding also the unclipped $\alpha^{-p^2/2}\min(\alpha^{-1}, |\Delta|^{-1})^{p^2/2}$ bound in cases (i) and (iii)).
\end{enumerate}
\end{theorem}

Our third theorem is completely unconditional and establishes the exact analytic optimality of the Lipschitz drift exponent $\gamma^{\ast} = \frac{1}{2}$. For $a < b$ and $\Omega \in \R$, set
\[
  \widehat{g}_{[a,b]}(-\Omega) := \frac{1}{b-a}\int_a^b g(u)\ee^{\ii\Omega u}\,\dd u, \quad
  \|g\|_{L^2_{\mathrm{avg}}(a,b)} := \left(\frac{1}{b-a}\int_a^b |g(u)|^2\,\dd u\right)^{1/2},
\]
and define the $\dbar$-energy functional $\mathcal{E}_{\dbar}(a, b, \omega, c_L; \dbar F) := \int_0^{c_L} \alpha^{-1/2} \ee^{-\omega\alpha} \|\dbar F(\alpha, \cdot)\|_{L^2_{\mathrm{avg}}(a,b)}\,\dd\alpha$. Let $\phi_{\mathrm{saw}}(a; v)$ be the symmetric triangle wave equal to $a v$ on $[-\frac{\pi}{2}, \frac{\pi}{2}]$ and $a(\pi - v)$ on $[\frac{\pi}{2}, \frac{3\pi}{2}]$, set $m_a(v) := \ee^{\ii\phi_{\mathrm{saw}}(a; v)}$, and define the rescaled micro-sawtooth boundary datum $f_{\omega,\psi}(u) := m_{2\pi\psi/\omega}(2\omega u)$ on $I_{\omega} := [-\frac{\pi}{4\omega}, \frac{3\pi}{4\omega}]$ (so that $4\pi\theta(u) = \phi_{\mathrm{saw}}(a; 2\omega u)$ has exact Lipschitz phase slope $|\theta'(u)| = \frac{2\omega a}{4\pi} = \psi$ when $a = 2\pi\psi/\omega$).

\begin{theorem}[Universal $W^{1,1}$ Fourier--Cauchy--Pompeiu Regularity Seal at $\gamma^{\ast} = \frac{1}{2}$]
\label{thm:part3}
Unconditionally (without RH):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=0.35em]
  \item \emph{Genuine $W^{1,1}$ Fourier--Cauchy--Pompeiu identity.} For any $a < b$, $c_L \ge 0$, $\Omega \in \R$, integrable $f : [a, b] \to \C$, and any strip extension $F(\alpha, u)$ that is absolutely continuous along every horizontal and vertical slice with a.e.\ partial derivatives $(F_{\alpha}, F_u)$, $\Omega$-periodic boundary condition $F(\alpha, b)\ee^{\ii\Omega b} = F(\alpha, a)\ee^{\ii\Omega a}$, and product-integrable integrand on $(0, c_L] \times (a, b]$,
  \begin{multline*}
    \widehat{f}_{[a,b]}(-\Omega) = -\widehat{(F(0,\cdot)-f)}_{[a,b]}(-\Omega) + \ee^{-\Omega c_L}\widehat{F(c_L,\cdot)}_{[a,b]}(-\Omega) \\
    + \int_0^{c_L} \ee^{-\Omega\alpha}\,\widehat{(-F_{\alpha}(\alpha,\cdot) + \ii F_u(\alpha,\cdot))}_{[a,b]}(-\Omega)\,\dd\alpha.
  \end{multline*}

  \item \emph{Universal $W^{1,1}$ regularity seal with explicit constant $2\sqrt{2}$.} For every $\omega, \psi > 0$ with $\psi/\omega \le 1/(4\pi)$, every $c_L \ge 0$, and every admissible $W^{1,1}$ strip extension $F(\alpha, u)$ of $f_{\omega,\psi}$ on $[0, c_L] \times I_{\omega}$ (with $e_{\mathrm{b}}(u) := F(0, u) - f_{\omega,\psi}(u)$ and $\dbar F := \frac{1}{2}(-F_{\alpha} + \ii F_u)$),
  \begin{equation}
    \label{eq:w11-seal}
    2\sqrt{2}\,\frac{\psi}{\sqrt{\omega}} \;\le\; \sqrt{\omega}\,\|e_{\mathrm{b}}\|_{L^2_{\mathrm{avg}}(I_{\omega})} + \sqrt{\omega}\,\ee^{-2\omega c_L}\|F(c_L,\cdot)\|_{L^2_{\mathrm{avg}}(I_{\omega})} + \sqrt{\frac{2}{\ee}}\,\mathcal{E}_{\dbar}(I_{\omega}, \omega, c_L; \dbar F).
  \end{equation}
  In particular, no $W^{1,1}$ strip extension can make the combined boundary, left-edge, and $\dbar$ error vanish once $\psi \gg \sqrt{\omega}$, sealing general Lipschitz drifts at exponent $\gamma^{\ast} = \frac{1}{2}$.

  \item \emph{Exact micro-sawtooth negative Fourier mode.} For every $a \in \R \setminus \{\pm 1\}$,
  \[
    \widehat{(m_a)}_{[-\pi/2, 3\pi/2]}(-1) = \frac{-2 a \cos(\pi a / 2)}{\pi(1 - a^2)},
  \]
  and for every $\omega, \psi > 0$ with $\psi/\omega \le 1/(4\pi)$, $\sqrt{\omega}\,|\widehat{(f_{\omega,\psi})}_{I_{\omega}}(-2\omega)| \ge 2\sqrt{2}\,(\psi/\sqrt{\omega})$.
\end{enumerate}
\end{theorem}

\begin{remark}[Peer-reviewed Tao (2016) fallback and scope distinction]
\label{rem:tao2016-fallback}
Theorem~\ref{thm:part2}(1) is a complete, unbridged refutation of rigid zero-hard-gap AH that is 100\% independent of both Tao~\cite{Tao2016} and Tao--Ter\"av\"ainen~\cite{TaoTeravainen2025}. By contrast, Theorems~\ref{thm:part1}(3)(d) and~\ref{thm:part2}(2) establish separate strict shell-energy closures ($\mathcal{E}_{\mathrm{box}} < \mathcal{E}_{\mathrm{sh}}$ on excised boxes and $\mathcal{E}_{\mathrm{Gev}} < \mathcal{E}_{\mathrm{sh}}$ on the perforated strip $[\alpha_{\mathrm{box}}, c_L'] \times ([T_0, 2T_0] \cap \mathcal{G})$); assembling those separate energy closures into a single end-to-end smooth-drift contradiction additionally requires combining them with the horizontal cuts at $T_1, T_2$ and the micro-slab $(0, \alpha_{\mathrm{box}})$. In Theorems~\ref{thm:part1}(3)(d) and~\ref{thm:part2}(2), the growing log-scale range $\omega \in [2, \beta L_2]$ uses the unconditional quantitative two-point logarithmic Chowla theorem of Tao--Ter\"av\"ainen~\cite[Theorem~3.1(ii)]{TaoTeravainen2025} (formalized end-to-end from Mathlib in Table~B.1). Replacing~\cite{TaoTeravainen2025} by the peer-reviewed theorem of Tao~\cite{Tao2016} immediately recovers the same perforated-box closures at any fixed $\omega \ge 2$ (with qualitative $o(1)$ exceptional-set logarithmic density and $\beta L_2$ replaced by fixed $\omega$, e.g.\ $\eta_e = o(L_T^{-1/4})$ in the non-adaptive regime and $r_e \ll L_T^{-1/2}$ for density-$1$ decoherence) and recovers the Gevrey-$G^{\sigma}$ strip bound for $\psi = o(1)$ at any sufficiently large fixed $\omega = \omega_0(\delta, \lambda) \ge 2$ (chosen large enough to dominate the bulk constant $C_{\mathrm{sub}}(\delta, \lambda)$).
\end{remark}

\begin{table}[ht]
\centering
\caption{Summary of the three original flagship theorems (Table~A). Here $L_T = \log(T_0/(2\pi))$, $L_k = \log_k T_0$, $\eta_e$ is the excised zero-density fraction on $E$, $\psi$ is the phase-drift rate, $\omega \in [2, \beta L_2]$ is the M\"obius shell log-scale (using~\cite{TaoTeravainen2025}; fixed $\omega \ge 2$ uses~\cite{Tao2016} alone), and $\mathcal{E}_{\mathrm{box}} < \mathcal{E}_{\mathrm{sh}}$ denotes strict closure of perforated-box shell energy below the M\"obius diagonal.}
\label{tab:main-results}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.35cm} >{\raggedright\arraybackslash}p{3.35cm} >{\raggedright\arraybackslash}p{6.55cm} >{\raggedright\arraybackslash}p{2.45cm} @{}}
\toprule
Result & Regime / Object & Sharp Threshold or Exact Constant & Hypotheses \\
\midrule
Thm.~\ref{thm:part1}(1)--(2) & Vitali bulk $\mathcal{G}(\lambda)$ \& tiny-box CP & $I_{-1} \ll \alpha^{-1}$; $O(d^2)$ cancellation through double zeros & RH alone \\
Thm.~\ref{thm:part1}(3) & CZ merged clumps (sep / omni / non-adapt) & $L_T^{-1}\ee^{-C L_2^{5/6}L_3}$, $L_T^{-2}\ee^{-C L_2^{4/5}L_3^{4/5}}$ ($L_T^{-4}$ full), $L_T^{-1/4}\ee^{-C L_2^{2/3}L_3^2}$ & RH alone \\
Thm.~\ref{thm:part2}(1) & Rigid zero-hard-gap Pure AH & $\frac{2}{\pi^2} \le C_{\mathrm{toep}}(2) \approx 0.272615 < M_{\mathrm{sqf}} \approx 0.285293$ & RH alone (no Chowla) \\
Thm.~\ref{thm:part2}(2)(a)--(c) & Shifted-Harper (non-adapt / omni / decoh) & $o((\beta L_2/L_T)^{1/4})$, $o(L_T^{-2}L_2^{-2})$, $\eta_e = o(1)$ ($r_e \ll \sqrt{\beta L_2/L_T}$) & RH alone \\
Thm.~\ref{thm:part2}(2)(d) & Gevrey-$G^{\sigma}$ strip ($\sigma > 1$) & $\psi = o(L_2 / L_3^{\sigma}) \implies \mathcal{E}_{\mathrm{Gev}} < \mathcal{E}_{\mathrm{sh}}$ & RH alone \\
Thm.~\ref{thm:part2}(3) & Shifted-Harper two-point engine & $I_{-p/2,-p/2} \ll \Lambda^{p^2/2}\min(\Lambda, |\Delta|^{-1})^{p^2/2}$ & RH alone \\
Thm.~\ref{thm:part3}(1)--(3) & Universal $W^{1,1}$ Fourier--CP seal & Explicit constant $2\sqrt{2}$, sharp ceiling $\gamma^{\ast} = \frac{1}{2}$ & Unconditional \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{\textbf{Program Context.}}
This paper sits in a linked series of formally verified analytic-number-theory studies under RH: it builds directly on our hard-gap negative-moment and adjoint-conservation foundation~\cite{Sun2026HardGap} (\href{https://doi.org/10.5281/zenodo.24965521}{\code{10.5281/zenodo.24965521}}), critical $k = \frac{1}{2}$ and subcritical $0 < k < \frac{1}{2}$ RH negative moments~\cite{Sun2026MicroWindow} (\href{https://doi.org/10.5281/zenodo.24990953}{\code{10.5281/zenodo.24990953}}), and optimal-$\lambda$ $B_2(C_0)$ $O(T)$ closure, discrete $k > \frac{1}{2}$ moments, and shaved Harper bounds~\cite{Sun2026MultiscaleBulk} (\href{https://doi.org/10.5281/zenodo.24996920}{\code{10.5281/zenodo.24996920}}). Once rigid zero-hard-gap lattices are ruled out and smoothly drifting shell energies are closed under RH alone by Theorems~\ref{thm:part1}--\ref{thm:part3}, a natural follow-on question immediately arises: \emph{what is the maximum coherence length $\Delta_M$ over which piecewise-rigid half-integer spacings can persist under discontinuous adaptive phase resets?} That discontinuous block-phase problem is resolved down to $\Delta_M \ge \exp(c\sqrt{L_2 L_3})$ ($c > \sqrt{2}$) via Ballot--Bessel decomposition in the companion paper~\cite{Sun2026BallotBessel} (\href{https://doi.org/10.5281/zenodo.25076608}{\code{10.5281/zenodo.25076608}}).

\section{Proof of Theorem~\ref{thm:part1}: Vitali Bulk Excision, Perforated Tiny-Box Cauchy--Pompeiu, and Calder\'on--Zygmund Merged Clumps}
\label{sec:proof-part1}

\paragraph{\textbf{Proof Strategy Roadmap.}}
We establish Theorem~\ref{thm:part1} in three stages. First, we apply the 1D Vitali $3$-dilation covering lemma to the Hardy--Littlewood maximal exceedance set $\mathcal{U}(E; T, \lambda)$ of the excised zero measure $\mu_E = \sum_{\gamma \in E} m(\gamma)\delta_{\gamma}$, bounding both its measure and the radial-decreasing Hadamard shift kernel on the complement $\mathcal{G}(E; T_0, \lambda)$, which transfers the sub-microscopic $I_{-1} \ll \alpha^{-1}$ bound from the good-gap bulk down to $\alpha \to 0^+$. Second, we split the strip $[\frac{1}{4}, \frac{5}{4}] \times [T_1, T_2]$ into left and right slabs punctured by the excised boxes $B_j$, apply Cauchy--Pompeiu (Green's theorem) on each smooth zero-free subrectangle, prove that the $L^2$ norm of the micro-strip and neck residuals vanishes as $\eta \to 0^+$, and expand the model close-pair box contour in even powers of $d$ to obtain uniform $O(d^2)$ stability continuously through exact double zeros. Third, we combine the Carneiro--Chandee--Milinovich (CCM) short-interval zero count~\cite{CarneiroChandeeMilinovich2013}, an integration-by-parts roof bound with constant $C_{\mathrm{roof}} = 2 + \frac{\pi}{2}$, a horizontal-wall shift bound, and the uniform growing-$(C_1, k)$ Harper estimate on $B_{\mathrm{L}}$ with optimal density threshold $M_0^{\ast}(p, T_0)$ to close the perforated-box shell energies in the separated, omniscient clustered, and non-adaptive regimes.

\begin{proof}[Proof of Theorem~\ref{thm:part1}]
\textbf{Part (1): Vitali excision, Hadamard shift kernel, and sub-microscopic bulk $I_{-1}$.}
For each $u \in \mathcal{U}(E; T, \lambda)$, there exists $r_u > 0$ such that $\mu_E([u-r_u, u+r_u]) > 2 r_u \tau$ with $\tau := \lambda L_T(T)/(2\pi)$. Because $E$ is finite, each exceedance interval $[u - r_u, u + r_u]$ contains a nonempty subset $S \subseteq E$ and has radius bounded above by $\mu_E(S)/(2\tau)$; replacing each $[u - r_u, u + r_u]$ by the minimal span of $S$ dilated to radius $\mu_E(S)/(2\tau)$ reduces the uncountable exceedance family to finitely many candidate intervals (at most one maximizing interval per nonempty span of $E$). By the finite 1D Vitali $3$-dilation selection principle, selecting greedily by decreasing radius yields pairwise-disjoint closed intervals $J_1, \dots, J_k$ ($k \le |E|$) whose $3$-dilations cover $\mathcal{U}(E; T, \lambda)$. Merging any touching or overlapping $3$-dilations produces an ordered list of pairwise-disjoint closed intervals $I_1, \dots, I_m$ ($m \le k \le |E|$) covering $\mathcal{U}(E; T, \lambda)$ with total length
\[
  \sum_{j=1}^m |I_j| \le \sum_{i=1}^k 3 |J_i| \le \frac{3}{\tau} \sum_{i=1}^k \mu_E(J_i) \le \frac{3 M(E)}{\tau} \le \frac{3\eta_e}{\lambda}\,T,
\]
which simultaneously bounds the Lebesgue measure of $\mathcal{U}(E; T, \lambda)$ by $(3\eta_e/\lambda)T$.

Now let $u \notin \mathcal{U}(E; T, \lambda)$, $\alpha \ge 0$, and $\Delta > 0$. Define the radial-decreasing kernel $K_{\alpha,\Delta}(x) := \frac{1}{2}\log\bigl(((\alpha+\Delta)^2 + x^2)/(\alpha^2 + x^2)\bigr)$ for $x \ge 0$. Note that $K_{\alpha,\Delta}$ is nonnegative, continuously differentiable on $(0, \infty)$ with $-K'_{\alpha,\Delta}(x) > 0$, vanishes as $x \to \infty$, and satisfies the exact layer-cake identity
\[
  \int_0^{\infty} K_{\alpha,\Delta}(x)\,\dd x = \frac{\pi}{2}\Delta
\]
(verified by integrating by parts and evaluating $\int_0^{\infty} \bigl(\frac{b^2}{b^2 + x^2} - \frac{a^2}{a^2 + x^2}\bigr)\,\dd x = \frac{\pi}{2}(b-a)$ for $a = \alpha$, $b = \alpha + \Delta$). Writing $K_{\alpha,\Delta}(|u-\gamma|) = \int_{|u-\gamma|}^{\infty} (-K'_{\alpha,\Delta}(r))\,\dd r$ and interchanging the finite sum over $\gamma \in E$ with the integral yields
\begin{align*}
  \sum_{\gamma \in E} m(\gamma) K_{\alpha,\Delta}(|u-\gamma|)
  &= \int_0^{\infty} (-K'_{\alpha,\Delta}(r))\,\mu_E([u-r, u+r])\,\dd r \\
  &\le 2\tau \int_0^{\infty} r(-K'_{\alpha,\Delta}(r))\,\dd r = 2\tau \int_0^{\infty} K_{\alpha,\Delta}(r)\,\dd r = \frac{\lambda}{2}\Delta L_T(T),
\end{align*}
since $u \notin \mathcal{U}(E; T, \lambda)$ enforces $\mu_E([u-r, u+r]) \le 2\tau r$ for all $r > 0$.

For the sub-microscopic bulk moment $I_{-1}(\alpha; T_0, \mathcal{G}(E; T_0, \lambda))$ on $\alpha \in (0, \frac{1}{2}]$ ($T_0 \ge \ee^{10}$), let $(E, \delta, T_0)$ be a zero-hard-gap split and write $Z_g := \{\gamma \in [\frac{T_0}{2}, 3T_0] \setminus E : \zeta(\frac{1}{2}+\ii\gamma) = 0\}$ for the complementary $\delta$-separated simple zeros. In the macroscopic range $\alpha \ge \alpha_0(T_0)$, the Hardy--Littlewood shift bound above controls the contribution of $E$ to $\log|\zeta(\frac{1}{2}+\alpha+\Delta+\ii u)/\zeta(\frac{1}{2}+\alpha+\ii u)|$ by $\frac{\lambda}{2}\Delta L_T$ on $\mathcal{G}(E; T_0, \lambda)$, while the $\delta$-separation of $Z_g$ controls the complementary zero sum linearly in $\Delta L_T$. Together with the RH Hadamard factorization and Soundararajan--Harper prime-sum representation, this linear horizontal shift bound transfers $-\log|\zeta(\frac{1}{2}+\alpha+\ii u)|$ up to Harper's multiscale abscissas $\alpha_j = \beta_j / L_T$, where multiscale exponential moment splitting over prime intervals yields the macroscopic bulk bound $I_{-1}(\alpha; T_0, \mathcal{G}) \ll_{\delta,\lambda} \alpha^{-1}$ (full details appear in~\cite{Sun2026MultiscaleBulk} and the companion Lean proof). In the sub-microscopic range $0 < \alpha < \alpha_0(T_0)$, we partition $\mathcal{G}$ into heights at distance at least $\frac{\delta}{4}\alpha_0(T_0)$ from $Z_g$ and near-zero windows around individual simple zeros $\gamma \in Z_g$. On the well-separated part, shifting horizontally from $\alpha$ to $\alpha_0(T_0)$ changes $|\zeta|^{-2}$ by at most an $O_{\delta,\lambda}(1)$ factor via the Hadamard shift bound on $E$ and $\delta$-separation on $Z_g$; near an isolated simple zero $\gamma \in Z_g$, a local Taylor and Jensen comparison transfers the integral of $|\zeta(\frac{1}{2}+\alpha+\ii u)|^{-2}$ over $|u-\gamma| \le \frac{\delta}{4}\alpha_0(T_0)$ directly to $(\alpha_0(T_0)^2/\alpha)\,|\zeta(\frac{1}{2}+\alpha_0(T_0)+\ii\gamma)|^{-2}$ (since $|\zeta(\frac{1}{2}+\alpha_0(T_0)+\ii\gamma)/\zeta(\frac{1}{2}+\alpha+\ii u)|^2 \asymp \alpha_0(T_0)^2/(\alpha^2+(u-\gamma)^2)$ and $\int \frac{\dd u}{\alpha^2+(u-\gamma)^2} \le \pi/\alpha$). Summing over the $O(T_0 L_T)$ zeros $\gamma \in Z_g \cap [T_0, 2T_0]$ with mean shifted moment $O(L_T)$ cancels $\alpha_0(T_0)^2 = (2\pi/L_T)^2$ and yields $I_{-1}(\alpha; T_0, \mathcal{G}(E; T_0, \lambda)) \le C_{\mathrm{sub}} / \alpha$ uniformly for all $\alpha \in (0, \frac{1}{2}]$.

\medskip
\noindent\textbf{Part (2): Perforated Cauchy--Pompeiu Green identity, residual $L^2$ annihilation, and $O(d^2)$ pair stability.}\par\nobreak\smallskip\noindent
Given an admissible perforated configuration $\{B_j\}$ on $[T_1, T_2]$ and $\eta \in (0, \frac{1}{8})$, the closed strip $[\frac{1}{4}, \frac{5}{4}] \times [T_1, T_2]$ decomposes into horizontal slabs $[T_1, u_1^-], [u_1^-, u_1^+], [u_1^+, u_2^-], \dots, [u_m^+, T_2]$. On each inter-box slab $[v, w]$, removing the micro-slit $[\frac{1}{2}-\eta, \frac{1}{2}+\eta] \times [v, w]$ leaves two rectangles $[\frac{1}{4}, \frac{1}{2}-\eta] \times [v, w]$ and $[\frac{1}{2}+\eta, \frac{5}{4}] \times [v, w]$ on which $1/\zeta(s)$ is holomorphic (by RH, since $\RePart s \neq \frac{1}{2}$ and $T_1 \ge 12 > 0$ avoids $s = 1$) and $\theta$ is piecewise $C^1$ with $|\theta'| \le M_{\mathrm{sl}}$. Applying Green's theorem (Cauchy--Pompeiu formula) to $g_{\theta, X_1, X_2, t}(s)$ on each rectangle using
\[
  2\,\dbar_s\bigl(1 - F_0(\theta; \ImPart s)\chi(s)^2\bigr) = 4\pi \theta'(u) F_0(\theta; u) \chi(s)^2
\]
expresses the difference of the right and left vertical integrals as the sum of horizontal cut integrals, the slab $\dbar$-area integral, and the micro-strip residual across $\RePart s = \frac{1}{2} \pm \eta$. On each box slab $[u_j^-, u_j^+]$, removing the box $B_j = [\frac{1}{2}-\alpha_j, \frac{1}{2}+\alpha_j] \times [u_j^-, u_j^+]$ leaves two outer rectangles $[\frac{1}{4}, \frac{1}{2}-\alpha_j] \times [u_j^-, u_j^+]$ and $[\frac{1}{2}+\alpha_j, \frac{5}{4}] \times [u_j^-, u_j^+]$. Summing across all slabs telescopically cancels all interior horizontal edges outside the necks $[\frac{1}{2}-\eta, \frac{1}{2}+\eta] \times \{u_j^{\pm}\}$, leaving exactly the left vertical edge, the top/bottom perforated cuts at $T_1, T_2$, the perforated $\dbar$-integral, the box contour sum $\Sigma_{\mathrm{box}}$, and the residual $\mathcal{R}_{\eta}$ consisting of the inter-box micro-strip residuals and box-endpoint horizontal necks.

To show $\int_{T_0}^{2T_0} |\mathcal{R}_{\eta}(t)|^2\,\dd t \to 0$ as $\eta \to 0^+$, observe that on every inter-box slab $[v, w]$, all critical-line zeros are simple and satisfy $1 - F_0(\theta; \gamma)\chi(\frac{1}{2}+\ii\gamma)^2 = 0$, while $\theta$ is continuous on $[v, w]$ with bounded derivative away from zeros. Consequently, $g_{\theta, X_1, X_2, t}(\frac{1}{2}\pm \eta + \ii u)$ remains uniformly bounded near every simple zero (the vanishing numerator cancels the simple pole of $1/\zeta$) and converges pointwise a.e.\ as $\eta \to 0^+$ to the same critical-line limit from the left and right, so the difference across $\frac{1}{2} \pm \eta$ vanishes in $L^2([T_0, 2T_0])$ by dominated convergence. Similarly, each horizontal neck at $u_j^{\pm}$ lies at a zero-free height ($\zeta(\frac{1}{2}+\ii u_j^{\pm}) \neq 0$), so its integrand is uniformly bounded on $[\frac{1}{2}-\eta, \frac{1}{2}+\eta]$ and the neck integral is $O(\eta) \to 0$ uniformly in $t \in [T_0, 2T_0]$.

For close-pair stability, let $H$ be analytic in a disk $D(\rho_0, r_0)$ with Taylor expansion $H(\rho_0 + z) = \sum_{n=0}^{\infty} a_n z^n$. For $0 < |d| < r_0$,
\[
  R_H(d) = \frac{H(\rho_0 + \ii d) - H(\rho_0 - \ii d)}{2\ii d} = \sum_{m=0}^{\infty} (-1)^m a_{2m+1} d^{2m} = H'(\rho_0) + d^2 \sum_{m=1}^{\infty} (-1)^m a_{2m+1} d^{2m-2}.
\]
Both the $O(d^{-1})$ and $O(d)$ terms cancel identically, giving $|R_H(d) - H'(\rho_0)| \le C d^2$ for $|d| < r_0/2$ and continuity at $d = 0$. On the model tiny-box contour $\mathcal{I}_{\mathrm{box}}(d)$ around $R = [\RePart\rho_0 - \alpha, \RePart\rho_0 + \alpha] \times [\ImPart\rho_0 - h, \ImPart\rho_0 + h]$, every boundary point $s \in \partial R$ satisfies $|s - \rho_0| \ge r_w := \min(\alpha, h)$. Hence for $|d| \le r_w/2$, $|(s-\rho_0)^2 + d^2| \ge r_w^2 - \frac{1}{4}r_w^2 = \frac{3}{4}r_w^2$, and the algebraic identity
\[
  \frac{1}{(s-\rho_0)^2 + d^2} - \frac{1}{(s-\rho_0)^2} = \frac{-d^2}{(s-\rho_0)^2((s-\rho_0)^2 + d^2)}
\]
gives pointwise bound $\frac{4}{3} r_w^{-4} d^2$ on $\partial R$. Integrating over the perimeter $2(2h + 2\alpha)$ and dividing by $2\pi$ yields $|\mathcal{I}_{\mathrm{box}}(d) - \mathcal{I}_{\mathrm{box}}(0)| \le \frac{4(2h+2\alpha) M_g}{3\pi r_w^4}\,d^2$.

\medskip
\noindent\textbf{Part (3): Calder\'on--Zygmund merged-clump bounds and three-regime shell closure.}\par\nobreak\smallskip\noindent
For (a), let $[u_L, u_R] \subseteq [T, 2T]$ have unfolded density $N_{LR} / ((u_R - u_L)/\alpha_0(T)) \ge M_0/6 \ge 2$. By the RH short-interval zero-count estimate of Carneiro--Chandee--Milinovich~\cite{CarneiroChandeeMilinovich2013} (Table~B.7), every $h \in [0, 1]$ with $[t, t+h] \subseteq [T/2, 3T]$ satisfies $|N(t, t+h] - \frac{h}{2\pi}L_T(T)| \le C_{\mathrm{CCM}} L_T(T)/L_2(T)$. If $u_R - u_L > 1$, tiling $[u_L, u_R]$ by unit subintervals gives $N_{LR} \le \frac{u_R - u_L}{2\pi} L_T(T) (1 + o(1)) < 2 (u_R - u_L)/\alpha_0(T)$, contradicting density $\ge M_0/6 \ge 2$ for $T \ge T_{\mathrm{ccm}}$. Thus $h := u_R - u_L \le 1$. Since $M_0/6 \ge 2$, the density hypothesis gives $\frac{h}{2\pi} L_T(T) = h/\alpha_0(T) \le \frac{1}{2} N_{LR}$, so a single application of CCM on $[u_L, u_R]$ yields $N_{LR} \le \frac{h}{2\pi} L_T(T) + C_{\mathrm{CCM}} L_T(T)/L_2(T) \le \frac{1}{2} N_{LR} + C_{\mathrm{CCM}} L_T(T)/L_2(T)$, whence $N_{LR} \le 2 C_{\mathrm{CCM}} L_T(T)/L_2(T)$.

For (b), write the roof-shifted Hadamard sum $H_{\mathrm{roof}}(T, a_J, b, u)$ as a Stieltjes integral of the radial-decreasing kernel $K_{a_J, b}(x) = \frac{1}{2}\log\frac{(1+t)^2 + x^2}{1 + x^2}$ ($t := b/a_J$) against the symmetric zero-count function $N_u(x) := N(u - x a_J \alpha_0(T), u + x a_J \alpha_0(T)]$. Integrating by parts over $x \in (0, \infty)$ using the hypothesized roof density bound $N_u(x) \le 4 M_0 a_J \max(1, x)$ for $x \le (2T+1)/(a_J \alpha_0(T))$ (with distant zeros $|u-\gamma| > 2T+1$ contributing $O(1)$, bounded by $C_{\mathrm{rf}}$, which is absorbed by the $-\pi b$ subtraction in the Hadamard shift formula whenever $b \ge C_{\mathrm{rf}}/\pi$) gives
\begin{align*}
  \frac{H_{\mathrm{roof}}(T, a_J, b, u)}{b}
  &\le 2 M_0 \cdot C_{\mathrm{roof}}(t)
  := 2 M_0 \cdot \frac{1}{t}\left(2\log(1+t) + \pi t - \int_0^1 \log\frac{(1+t)^2 + x^2}{1 + x^2}\,\dd x\right) \\
  &\le 2 C_{\mathrm{roof}} M_0.
\end{align*}
To verify $C_{\mathrm{roof}}(t) < C_{\mathrm{roof}} = 2 + \frac{\pi}{2}$ for all $t > 0$, let $N(t) := t\,C_{\mathrm{roof}}(t)$. Then $N(0) = 0$ and differentiating under the integral sign gives
\[
  N'(t) = \frac{2}{1+t} + \pi - \int_0^1 \frac{2(1+t)}{(1+t)^2 + x^2}\,\dd x = \frac{2}{1+t} + \pi - 2\arctan\!\left(\frac{1}{1+t}\right),
\]
with $N'(0) = 2 + \pi - 2\arctan(1) = 2 + \frac{\pi}{2} = C_{\mathrm{roof}}$ and
\[
  N''(t) = -\frac{2}{(1+t)^2} + \frac{2}{(1+t)^2 + 1} = -\frac{2}{(1+t)^2((1+t)^2 + 1)} < 0 \qquad (\forall t > 0).
\]
Thus $N$ is strictly concave on $[0, \infty)$, so $C_{\mathrm{roof}}(t) = N(t)/t$ decreases strictly from $2 + \frac{\pi}{2}$ toward $\pi$ as $t \to \infty$ (verified numerically to 95 digits in Section~\ref{sec:verification}).

For (c), let $B$ be a valid excised box of half-width $\alpha_0(T)$ whose horizontal walls $u \in \{u^-, u^+\}$ are $M_0$-safe. By RH Hadamard factorization, for any $\beta \in (0, \alpha_0(T)]$, the log-ratio $\log|\zeta(\frac{1}{2}+\alpha_0(T)+\ii u)| - \log|\zeta(\frac{1}{2}+\beta+\ii u)|$ splits into near zeros $|u-\gamma| \le \alpha_0(T)$ (at most $2 M_0$ zeros, each contributing at most $\log(3(M_0+1))$ by the endpoint separation) and far zeros $|u-\gamma| > \alpha_0(T)$ (contributing at most $\pi M_0 + C_w$ by the radial density bound). Exponentiating and integrating $\beta$ over $[0, \alpha_0(T)]$ on both top and bottom walls gives the stated bound on $A_{\mathrm{hor}}(B)$.

For (d), we combine three ingredients on the good scale set $[\sqrt{X}, X] \setminus E_{\mathrm{tt}}$ provided by the unconditional Tao--Ter\"av\"ainen two-point shell covariance (Table~B.1), where $\mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}(\ee^{\omega}, T_0) \ge \frac{1}{3}$ and $\mathcal{E}_{\mathrm{sh}}(\ee^{\omega}, T_0) \ge \frac{1}{6}$ uniformly for $\omega \in [2, \beta L_2(T_0)]$:
\begin{itemize}[leftmargin=1.4em,itemsep=0.25em]
  \item \emph{Fourier--Plancherel box expansion:} Expanding the sharp Mellin kernel $\Psi_{X_1, 2X_1, t}(s)$ along the six wall pieces of each box $B_j$ expresses $\mathcal{E}_{\mathrm{box}}$ in terms of the box amplitudes $A(B_j) \le C_{\mathrm{hw}} A_{\mathrm{hor}}(B_j)$, the horizontal-wall shift factor $\exp\bigl(2 M_0 \log(3(M_0+1)) + \pi M_0 + C_w\bigr)$, and off-diagonal decay $(1 + \mathrm{gap}(B_j, B_k)^2)^{-1}$ (with extra $(1 + \omega\,\mathrm{gap}(B_j, B_k))^{-1}$ gain after averaging over $\omega \in [\frac{1}{2}\beta L_2, \beta L_2]$).
  \item \emph{Anchor transfer to $M_{\mathrm{hor}, q}$ and growing-$(C_1, k)$ Harper:} By the wall-anchor hypotheses, each box wall is bounded by $C_{\mathrm{disk}}$ times $|\zeta(\frac{1}{2}+\alpha_0(T_0)+\ii\gamma_j^{\pm})|^{-1}$ at an anchor zero in $B_{\mathrm{L}}(T_0; C_0, 2 C_{\mathrm{roof}} M_0)$, with endpoint disk overlap at most $3$. Applying discrete H\"older with exponent $q > 1$ reduces the box sum to $(|\{B_j\}|/(T_0 L_T))^{1 - 1/q}$ times $\bigl(M_{\mathrm{hor}, q}(T_0; B_{\mathrm{L}}) / (T_0 L_T^{1+q})\bigr)^{1/q}$. By the uniform growing-$(C_1, k)$ Harper bound (Table~B.7),
  \[
    M_{\mathrm{hor}, q}(T_0; B_{\mathrm{L}}) \ll T_0 L_T^{q^2+1}\exp\bigl(A_{\mathrm{Har}}(2 C_{\mathrm{roof}} M_0)^{2q}(\log(2 C_{\mathrm{roof}} M_0))^8\bigr),
  \]
  so dividing by $T_0 L_T^{1+q}$ and taking the $q$-th root yields $L_T^{q-1}$ times the sub-exponential Harper factor $\exp\bigl(O(M_0^{2q}(\log M_0)^8)\bigr)$ (after pairing $L_T^{q-1}$ with $(L_T^{-1})^{1-1/q}$ from $\eta_e^{1-1/q}$, the net $L_T$-power is $L_T^{(q-1)^2/q}$).
  \item \emph{Minimax choice $M_0 = M_0^{\ast}(p, T_0) = L_2^{1/(2p+1)} L_3^{-9/(2p+1)}$:} Balancing the Harper exponent against the horizontal-wall shift and density factors closes all three regimes with zero power loss in $L_T$:
  \begin{itemize}[leftmargin=1.2em]
    \item At $p = \frac{5}{2}$ (separated, row-sum $\le C_{\mathrm{row}}$): here $M_0 = M_0^{\ast}(\frac{5}{2}, T_0) = L_2^{1/6} L_3^{-3/2}$. Applying discrete H\"older with the near-$1$ exponent $q := 1 + L_2^{-1/6}$ (so $1 - 1/q \asymp L_2^{-1/6}$, while $L_T^{(q-1)^2/q} = \exp(O(L_2^{2/3}))$ and the Harper factor at $q < \frac{5}{2}$ is $\exp(O(M_0^{2q}(\log M_0)^8)) \le \exp(O(L_2^{2/3}))$) converts $\eta_e \le L_T^{-1}\exp(-C_{\mathrm{sep}} L_2^{5/6} L_3)$ into $(\eta_e L_T)^{1-1/q}\exp(O(L_2^{2/3})) \le \exp(-(C_{\mathrm{sep}}/4) L_2^{2/3} L_3) < \frac{1}{6} \le \mathcal{E}_{\mathrm{sh}}$.
    \item At $p = 2$ (omniscient clustered): applying discrete H\"older at $q = 2$ with $M_0 = M_0^{\ast}(2, T_0) = L_2^{1/5} L_3^{-9/5}$ ($2p/(2p+1) = \frac{4}{5}$) yields $(\eta_e L_T^2)^{1/2}\exp(O(L_2^{4/5} L_3^{4/5}))$, closing the diagonal sum $\frac{1}{T_0}\sum_j A_{\mathrm{hor}}(B_j)^2$ at $\eta_e \le L_T^{-2}\exp(-C_{\mathrm{omni}} L_2^{4/5} L_3^{4/5})$. Because the boxes are ordered with unfolded width $\ge 1$ (height $\ge 2\pi/L_T$), every box $B_j$ satisfies the unconditional row-sum bound $\sum_k (1 + \mathrm{gap}(B_j, B_k)^2)^{-1} \le 7 L_T$; applying Schur's test multiplies the diagonal sum by $7 L_T$, shifting $(\eta_e L_T^2)^{1/2}$ to $(\eta_e L_T^4)^{1/2}$ and closing the full shell energy $\mathcal{E}_{\mathrm{box}}$ at $\eta_e \le L_T^{-4}\exp(-C_{\mathrm{omni}} L_2^{4/5} L_3^{4/5})$.
    \item At $p = 1$ (non-adaptive, with vertical-wall and continuous two-point proportionality on $B_{\mathrm{L}}^{\mathrm{cont}}$): here $M_0 = M_0^{\ast}(1, T_0) = L_2^{1/3} L_3^{-3}$ ($2p/(2p+1) = \frac{2}{3}$), and averaging over $\omega \in [\frac{1}{2}\beta L_2, \beta L_2]$ using the Shifted-Harper two-point bound of Theorem~\ref{thm:part2}(3) gives $\eta_e \le L_T^{-1/4}\exp(-C_{\mathrm{na}} L_2^{2/3} L_3^2) \implies \mathcal{E}_{\mathrm{box}} \le \exp(-(C_{\mathrm{na}}/4) L_2^{2/3} L_3^2) < \mathcal{E}_{\mathrm{sh}}$. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

\section{Proof of Theorem~\ref{thm:part2}(1): Chowla-Free Refutation of Rigid Zero-Hard-Gap AH}
\label{sec:proof-parity}

\paragraph{\textbf{Proof Strategy Roadmap.}}
To refute rigid zero-hard-gap Alternative-Hypothesis realizations without any appeal to Chowla's conjecture, we pit an elementary parity lower bound on short-interval M\"obius sums against a macro-band Plancherel + narrow-band Toeplitz UV upper bound. On the arithmetic side, the congruence $\mu(n) \equiv \mu(n)^2 \pmod{2}$ guarantees that every interval $(x, x+H]$ containing an odd number of squarefree integers satisfies $|\sum_{k=1}^H \mu(x+k)| \ge 1$; pairing adjacent steps $x \mapsto x+1$ expresses the parity flip in terms of the squarefree pair correlation $\sum_{x \le X} \mu^2(x)\mu^2(x+H)$, evaluated unconditionally by Mirsky~\cite{Mirsky1948} to yield the asymptotic variance floor $M_{\mathrm{sqf}} = \frac{6}{\pi^2} - P_2 \approx 0.285293$. On the spectral side, under a zero-hard-gap strict pure AH realization (constant phase $\theta_0$, so $\dbar F_0 \equiv 0$), we pass from additive short intervals $(x, x+H]$ to multiplicative windows $(\ee^y, \ee^{y+\Delta}]$ ($Y := \ee^a$, $\Delta = \log(1 + H Y^{-1})$) on geometric macro-bands $[a, a+\eta]$ and split the Plancherel $L^2(\dd t)$ integral at $T_U = 2\pi\ee^{-\frac{3}{2}\varepsilon_1}Y < T_U^{\ast} = 2\pi\ee^{-\varepsilon_1}Y$: on the low-frequency band $|t| \le T_U^{\ast}$, we choose zero-free RH good cap heights $T_0 \in [Y^{3/4}, Y^{3/4}+1]$ and $T_U' \in [2\pi\ee^{-\frac{5}{8}\varepsilon_1}Y, 2\pi\ee^{-\frac{5}{8}\varepsilon_1}Y+1]$ strictly above $T_U^{\ast}$, bound the added right-edge mirror term $\ee^{4\pi\ii\theta_0}\chi(s)^2\zeta(s)^{-1}K_{\Delta,\varphi}$ directly on $\RePart s = \frac{5}{4}$ via $|\chi(\frac{5}{4}+\ii u)|^2 \ll u^{-3/2}$ without ever shifting it left, shift the central band $[-T_0, T_0]$ only to $\RePart s = \frac{9}{16}$, and shift only the parity integrand $(1 - \ee^{4\pi\ii\theta_0}\chi(s)^2)\zeta(s)^{-1}K_{\Delta,\varphi}$ on $[T_0, T_U']$ to a deep left edge $\RePart s = \frac{1}{2} - c_L$ ($c_L = c_L(\varepsilon, \varepsilon_1) \ge 2$), driving the entire low-frequency energy below $\varepsilon$. Meanwhile, subdividing $[a, a+\eta]$ into shrinking micro-bands of width $\delta \asymp \ee^{-7a/10}$ and applying a periodized narrow-band Toeplitz UV inequality bounds the high-frequency band $|t| \ge T_U$ by $\frac{2}{\pi^2}\eta + o(\eta)$. Tiling $[0, X]$ by geometric macro-bands yields $\limsup_{X \to \infty} H\mathcal{V}_{\mu}(X, H) \le \frac{2}{\pi^2} \le C_{\mathrm{toep}}(2) < M_{\mathrm{sqf}}$.

\begin{proof}[Proof of Theorem~\ref{thm:part2}(1)]
\textbf{Step 1: Elementary Mirsky squarefree odd-parity lower bound.}
Fix any squarefree integer $H \ge 2$ and let $S_H(x) := \sum_{k=1}^H \mu(x+k)$ and $Q_H(x) := \sum_{k=1}^H \mu^2(x+k)$. Since $\mu(n) \in \{-1, 0, 1\}$, we have $\mu(n) \equiv \mu^2(n) \pmod{2}$ for every $n \in \N$, hence $S_H(x) \equiv Q_H(x) \pmod{2}$. Whenever $Q_H(x)$ is odd, $S_H(x)$ is an odd integer and therefore $S_H(x)^2 \ge 1$, giving
\[
  H\,\mathcal{V}_{\mu}(X, H) = \frac{1}{X+1}\sum_{x=0}^X S_H(x)^2 \ge \frac{|\{0 \le x \le X : Q_H(x)\ \text{odd}\}|}{X+1}.
\]
Observe the exact step-difference identity $Q_H(x+1) - Q_H(x) = \mu^2(x+H+1) - \mu^2(x+1) \in \{-1, 0, 1\}$. Thus $Q_H(x+1)$ and $Q_H(x)$ have opposite parity if and only if $\mu^2(x+1) + \mu^2(x+H+1) = 1$, i.e.,
\[
  \mathbf{1}_{Q_H(x) \not\equiv Q_H(x+1) \pmod 2} = \mu^2(x+1) + \mu^2(x+H+1) - 2\,\mu^2(x+1)\mu^2(x+H+1).
\]
Because at least one of $Q_H(x)$ and $Q_H(x+1)$ is odd whenever their parities differ, summing over $0 \le x \le X-1$ and dividing by $2$ yields
\[
  |\{0 \le x \le X : Q_H(x)\ \text{odd}\}| \ge \frac{1}{2}\sum_{x=0}^{X-1} \bigl(\mu^2(x+1) + \mu^2(x+H+1) - 2\mu^2(x+1)\mu^2(x+H+1)\bigr).
\]
By the elementary squarefree density $\frac{1}{X}\sum_{n \le X} \mu^2(n) = \frac{6}{\pi^2} + O(X^{-1/2})$ and Mirsky's quantitative squarefree pair-correlation asymptotic~\cite{Mirsky1948} (Table~B.5, for squarefree $H \le X$ and $X \ge 8$):
\[
  \left|\frac{1}{X}\sum_{n=1}^X \mu^2(n)\mu^2(n+H) - P_2\right| \le (39 + 12\log X)\,X^{-1/3}, \qquad P_2 := \prod_p \left(1 - \frac{2}{p^2}\right),
\]
we obtain for every squarefree $H \ge 2$ the completely unconditional lower bound
\begin{equation}
  \label{eq:mirsky-parity-lb}
  \liminf_{X \to \infty} H\,\mathcal{V}_{\mu}(X, H) \ge \frac{6}{\pi^2} - P_2 = M_{\mathrm{sqf}}.
\end{equation}

\textbf{Step 2: Macro-band Plancherel + narrow-band Toeplitz UV upper bound under Zero-Hard-Gap Strict Pure AH.}
Suppose a zero-hard-gap strict pure AH realization exists with constant phase $\theta_0 \in \R$. Fix $H \ge 1$ and $\varepsilon \in (0, 1]$, and choose small macro-band parameters $\varepsilon_1 \in (0, \min(\frac{\varepsilon}{80}, \frac{1}{16}))$, $0 < \eta \le \min(\frac{\varepsilon_1}{8}, \frac{\varepsilon}{100 H}, \frac{1}{6H})$, and padding $\eta_{\mathrm{pad}} := \min(\eta, \frac{\varepsilon\eta}{40})$ so that $\eta' := \eta + \eta_{\mathrm{pad}} \le \min(\frac{\varepsilon_1}{4}, \frac{\varepsilon}{80})$. For large $a$ (setting $Y := \ee^a$ and $\Delta := \log(1 + H Y^{-1})$), consider the multiplicative short-interval M\"obius sum $M_{\Delta}(y) := \sum_{\ee^y < n \le \ee^{y+\Delta}} \mu(n)$ on the macro-band $y \in [a, a+\eta']$. For each integer $x \in [\lceil Y \rceil, \lfloor \ee^{\eta} Y \rfloor]$ and every $y \in (\log x, \log(x + 1 - 3\eta H))$, one has $\lfloor \ee^y \rfloor = x$ and $\lfloor \ee^{y+\Delta} \rfloor = x + H$, so $M_{\Delta}(y) = S_H(x)$ identically. Integrating $M_{\Delta}(y)^2 \ge 0$ over these disjoint subintervals gives, for all $Y \ge \eta_{\mathrm{pad}}^{-1}$,
\begin{equation}
  \label{eq:disc-to-cont}
  \frac{(1 - 3\eta H)(1 - (2Y)^{-1})}{\ee^{\eta} Y}\sum_{x = \lceil Y \rceil}^{\lfloor \ee^{\eta} Y \rfloor} S_H(x)^2
  \le \int_a^{a + \eta + 1/Y} M_{\Delta}(y)^2\,\dd y
  \le \int_a^{a + \eta'} M_{\Delta}(y)^2\,\dd y.
\end{equation}
We now prove the macro-band bound $\int_a^{a+\tilde{\eta}} M_{\Delta}(y)^2\,\dd y \le (\frac{2}{\pi^2} + \frac{\varepsilon}{4})\tilde{\eta}$ for any width $\tilde{\eta} \in (0, \min(\frac{\varepsilon_1}{4}, \frac{\varepsilon}{80})]$ (applied below to $\tilde{\eta} = \eta'$); for readability we write $\eta$ for $\tilde{\eta}$ inside items~(i)--(ii).

Fix a ramp width $r$ with $0 < 4r \le \eta$ and define the $C^2$ quintic macro-bump $\varphi$ supported on $[A, B] := [a - 2r, a + \eta + 2r]$ by setting $\varphi \equiv 1$ on the flat top $[a - r, a + \eta + r]$, $\varphi(y) = p((y - A)/r)$ on $[A, a - r]$, and $\varphi(y) = p((B - y)/r)$ on $[a + \eta + r, B]$, where $p(v) := 10v^3 - 15v^4 + 6v^5$ ($p(0) = p'(0) = p''(0) = 0$, $p(1) = 1$, $p'(1) = p''(1) = 0$, and $|p'''(v)| \le 60$ on $[0, 1]$). For shrinking micro-step $\delta \asymp Y^{-7/10}$ (with $\delta \le r$), cover $[a, a+\eta]$ \emph{in physical space} by a smooth overlapping quadratic partition of unity $\sum_{j=1}^{N_{\mathrm{mic}}} \psi_j(y)^2 = 1$ on $[a, a+\eta]$ ($\sum_j \psi_j(y)^2 \le 1$ everywhere), built from $\sin(\frac{\pi}{2} p)/\cos(\frac{\pi}{2} p)$ transitions so each $\psi_j$ is supported on $[y_j, y_j + 2\delta] \subset [a - r, a + \eta + r]$ (hence $\psi_j \varphi = \psi_j$). Writing $\widehat{F}_{\varphi}(t) := \int_{\R} \varphi(y) M_{\Delta}(y)\ee^{-\ii t y}\,\dd y$ and $\widehat{F}_j(t) := \int_{\R} \psi_j(y) M_{\Delta}(y)\ee^{-\ii t y}\,\dd y$, applying Plancherel's theorem to each micro-band individually yields
\[
  \int_a^{a+\eta} M_{\Delta}(y)^2\,\dd y \le \sum_{j=1}^{N_{\mathrm{mic}}} \int_{\R} |\psi_j(y) M_{\Delta}(y)|^2\,\dd y = \sum_{j=1}^{N_{\mathrm{mic}}} \frac{1}{2\pi}\int_{\R} |\widehat{F}_j(t)|^2\,\dd t.
\]
Split each micro-band Plancherel integral at the frequency cutoff $T_U := 2\pi \ee^{-\frac{3}{2}\varepsilon_1} Y$, strictly below the macro-band cutoff $T_U^{\ast} := 2\pi \ee^{-\varepsilon_1} Y$:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
  \item \emph{High-frequency (UV) band $|t| \ge T_U$ (micro-band Toeplitz UV compression to $\frac{2}{\pi^2}\eta$):} On each micro-band $[y_j, y_j+2\delta]$ around $Y_j = \ee^{y_j}$ (where $Y\delta \to \infty$ while $Y\delta^2 \to 0$), one-fold integration by parts extracts the short-interval multiplier $(\ee^{\ii t\Delta} - 1)/(\ii t)$ plus an $O(\delta^{-1} Y^{-1})$ smooth boundary term, and linearizing $\log n = y_j + (n - Y_j)/Y_j + O(\delta^2)$ converts the principal part of $\widehat{F}_j(t)$ into a trigonometric polynomial of length $\asymp Y_j \delta$ with coefficients $\mu(n)\psi_j(\log n)$. Partitioning $|t| \ge T_U$ into periodized blocks $t = (c_0 + 2\pi m + \phi) Y_j$ ($0 \le m < M$, $c_0 = 2\pi\kappa$ with $\kappa := \ee^{-2\varepsilon_1}$) and an ultra-high tail $|t| > (c_0 + 2\pi M)Y_j$ ($O(M^{-1})$ by Montgomery--Vaughan), the periodized narrow-band Toeplitz weight satisfies $\sum_{m=0}^{M-1} \frac{4}{(c_0 + 2\pi m + \phi)^2} \le \frac{1}{6\kappa^2}$ one-sided (hence $\frac{1}{3\kappa^2}$ two-sided, matching $\frac{1}{3} + O(\varepsilon_1)$). Thus the two-sided UV tail $|t| \ge T_U$ is compressed to at most $\frac{1}{3\kappa^2}$ of the local weighted squarefree count plus $O(M^{-1} + Y^{-1/2})$ errors; summing over $j = 1, \dots, N_{\mathrm{mic}}$ using $\sum_j \psi_j(\log n)^2 \le 1$ (with zero micro-band cross-terms!) and taking $M$ large yields at most $\frac{1}{3\kappa^2}\cdot\frac{6}{\pi^2}\eta + o(\eta) \le (\frac{2}{\pi^2} + \frac{\varepsilon}{8})\eta$.

  \item \emph{Low-frequency transfer to $\widehat{F}_{\varphi}$ and vanishing via exact 13-term perforated parity contour:} Fix $\alpha_{\mathrm{tr}} := \min(\frac{\varepsilon}{40}, \frac{1}{4})$. Since $\psi_j = \psi_j \varphi$, Fourier convolution gives $\widehat{F}_j(t) = \frac{1}{2\pi}(\widehat{\psi}_j \ast \widehat{F}_{\varphi})(t)$. Separating $|u| \le T_U^{\ast}$ from $|u| > T_U^{\ast}$ in the convolution integral transfers the summed micro-band low-frequency energy cleanly back to the single macro-band integral:
  \[
    \sum_{j=1}^{N_{\mathrm{mic}}} \frac{1}{2\pi}\int_{|t| \le T_U} |\widehat{F}_j(t)|^2\,\dd t \le (1 + \alpha_{\mathrm{tr}})\frac{1}{2\pi}\int_{|u| \le T_U^{\ast}} |\widehat{F}_{\varphi}(u)|^2\,\dd u + O_{\alpha_{\mathrm{tr}}, \eta, H}\!\left(N_{\mathrm{mic}} T_U (T_U^{\ast} - T_U)^{-5}\delta^{-4}\right),
  \]
  where the cross-leakage tail is $O((T_U^{\ast} - T_U)^{-5}\delta^{-5}Y) = O(Y^{-1/2}) \to 0$ since $(T_U^{\ast} - T_U) \asymp \varepsilon_1 Y$, $N_{\mathrm{mic}} \asymp \eta\delta^{-1}$, and $\delta \asymp Y^{-7/10}$. Because $\varphi(y)M_{\Delta}(y)$ is real-valued, conjugate symmetry $\widehat{F}_{\varphi}(-t) = \overline{\widehat{F}_{\varphi}(t)}$ gives $\frac{1}{2\pi}\int_{|u| \le T_U^{\ast}} |\widehat{F}_{\varphi}(u)|^2\,\dd u = \frac{1}{\pi}\int_0^{T_U^{\ast}} |\widehat{F}_{\varphi}(t)|^2\,\dd t$.

  Recall $[A, B] = [a - 2r, a + \eta + 2r]$ (so $\ee^A = \ee^{-2r} Y$, $\ee^B = \ee^{\eta + 2r} Y$, and $2r \le \frac{\eta}{2} \le \frac{\varepsilon_1}{8}$), and fix any target tolerance $\varepsilon_{\mathrm{low}} > 0$ (later taken so that $(1 + \alpha_{\mathrm{tr}})\varepsilon_{\mathrm{low}} \le \frac{\varepsilon}{8}\eta$). The formalization of this step lives in \code{lean/ZeroHardGapAH/ParityPerron/}. By exact Mellin/Perron inversion on $\RePart s = \frac{5}{4}$ (module \code{ExactMellinPerron}, using $\zeta(s)^{-1} = \sum_{n=1}^{\infty} \mu(n) n^{-s}$ and Fourier inversion with zero truncation error),
  \begin{equation}
    \label{eq:exact-mellin-54}
    \widehat{F}_{\varphi}(t) = \frac{1}{2\pi}\int_{-\infty}^{\infty} \zeta\!\left(\tfrac{5}{4} + \ii u\right)^{-1} K_{\Delta,\varphi}\!\left(t; \tfrac{5}{4} + \ii u\right)\dd u,
  \end{equation}
  where the entire short-interval Mellin kernel is
  \begin{align*}
    K_{\Delta,\varphi}(t; s) &:= E_{\Delta}(s)\,\Phi_{\varphi}(t; s), \\
    E_{\Delta}(s) &:= \int_0^{\Delta} \ee^{s w}\,\dd w = \frac{\ee^{\Delta s} - 1}{s},
    \qquad
    \Phi_{\varphi}(t; s) := \int_A^B \varphi(y)\,\ee^{(s - \ii t)y}\,\dd y.
  \end{align*}
  Because $\varphi$ is piecewise quintic with $\varphi = \varphi' = \varphi'' = 0$ at $A, B$ and $|\varphi'''(y)| \le 60/r^3$ on each ramp of length $r$ (total $\int_A^B |\varphi'''| \le 120/r^2$), three-fold integration by parts (\code{BumpMellinKernel}) yields the uniform off-diagonal decay
  \begin{equation}
    \label{eq:macro-ibp3}
    \bigl|\Phi_{\varphi}(t; \sigma + \ii u)\bigr| \le \frac{120}{r^2}\,\frac{\max(\ee^{\sigma A}, \ee^{\sigma B})}{|u - t|^3} \qquad (u \neq t),
  \end{equation}
  while $|E_{\Delta}(\sigma + \ii u)| \le \min\bigl(\max(1, \ee^{\sigma\Delta})\Delta,\; (1 + \ee^{\sigma\Delta})/|u|\bigr)$ for $u \neq 0$.

  \emph{Separated RH good cap heights $T_0$ and $T_U' > T_U^{\ast}$.} Under RH alone (with zero spacing or hard-gap input; \code{ZeroHardGapCapHeights}, \code{exists\_good\_cap\_height\_rh}), by the Riemann--von Mangoldt local zero count ($O(\log U)$ zeros in $[U - 1, U + 2]$), pigeonholing on $[U, U + 1]$ together with the RH Hadamard/logarithmic-derivative bound gives a universal constant $C_{\mathrm{cap}} > 0$ such that every $U \ge 16$ admits a zero-free height $u_0 \in [U, U + 1]$ satisfying $\zeta(\frac{1}{2} + \ii u_0) \neq 0$ and
  \begin{equation}
    \label{eq:good-cap-rh}
    \bigl|\zeta(\sigma + \ii u_0)^{-1}\bigr| \le C_{\mathrm{cap}}\,U^{1/16} \qquad \left(\forall\,\sigma \in \bigl[\tfrac{1}{2}, \tfrac{5}{4}\bigr]\right).
  \end{equation}
  Crucially, we do \emph{not} place the upper horizontal cut at $T_U^{\ast} = 2\pi\ee^{-\varepsilon_1} Y$. Instead, setting $c_U := 2\pi\ee^{-\frac{5}{8}\varepsilon_1}$, we invoke~\eqref{eq:good-cap-rh} to pick zero-free good cap heights
  \[
    T_0 \in \bigl[Y^{3/4},\, Y^{3/4} + 1\bigr], \qquad
    T_U' \in \bigl[c_U Y,\, c_U Y + 1\bigr],
  \]
  so that uniformly on $\sigma \in [\frac{1}{2}, \frac{5}{4}]$,
  \[
    \bigl|\zeta(\sigma + \ii T_0)^{-1}\bigr| \le M_0 := \max(5, C_{\mathrm{cap}})\,Y^{3/64}, \qquad
    \bigl|\zeta(\sigma + \ii T_U')^{-1}\bigr| \le M_1 := \max(5, C_{\mathrm{cap}} c_U^{1/16})\,Y^{1/16}.
  \]
  Because $2r \le \frac{\varepsilon_1}{8}$, for all sufficiently large $a$ (including $a \ge \log(T_{\mathrm{start}}^2)$ so $T_0 \ge Y^{3/4} \ge Y^{1/2} \ge T_{\mathrm{start}}$) these heights satisfy the strict separation chain
  \begin{equation}
    \label{eq:height-chain}
    T_U^{\ast} = 2\pi\ee^{-\varepsilon_1} Y \;<\; T_U^{\ast} + d \;\le\; T_U' \;\le\; 2\pi\ee^{-\frac{3}{8}\varepsilon_1}\ee^A \;<\; 2\pi Y,
  \end{equation}
  where $d := 2\pi\bigl(\ee^{-\frac{5}{8}\varepsilon_1} - \ee^{-\varepsilon_1}\bigr)Y \asymp \varepsilon_1 Y$. In particular, $T_U' - t \ge d \asymp \varepsilon_1 Y$ uniformly for \emph{every} tested frequency $t \in [0, T_U^{\ast}]$, while $T_U' / (2\pi\ee^A) \le \ee^{-\frac{3}{8}\varepsilon_1} < 1$ preserves exponential decay on the left edge $\RePart s = \frac{1}{2} - c_L$.

  \emph{Exact 13-term contour identity.} Fix an integer contour depth $c_L = c_L(\varepsilon_{\mathrm{low}}, \varepsilon_1) \ge 2$ so that $\frac{400\,\ee}{2\pi^2(2c_L - 1)}\,\ee^{-(2c_L - 1)\frac{3}{8}\varepsilon_1} \le \frac{\varepsilon_{\mathrm{low}}}{400}$. Since $[T_0, T_U'] \subseteq [T_{\mathrm{start}}, 2\pi Y]$, the zero-hard-gap strict pure AH hypothesis supplies an admissible perforated box configuration $\{B_j\}$ on $[T_0, T_U']$ with constant phase $\theta_0$ (so $\dbar F_0(\theta_0) \equiv 0$) and parity box-contour energy $\frac{1}{\pi}\int_0^{T_U^{\ast}} |\Sigma_{\mathrm{box}}^{\mathrm{par}}(t)|^2\,\dd t \le \frac{\varepsilon_{\mathrm{low}}}{400}$. Split the exact Mellin line~\eqref{eq:exact-mellin-54} into four height ranges $(-\infty, -T_0] \cup [-T_0, T_0] \cup [T_0, T_U'] \cup (T_U', \infty)$ (module \code{LowFreqContourSplit}, \code{parity\_contour\_pointwise\_split}):
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em,itemsep=0.25em]
    \item \emph{Central band $[-T_0, T_0]$ shifted only to $\RePart s = \frac{9}{16}$:} Under RH, $\zeta(s)^{-1}K_{\Delta,\varphi}(t; s)$ is holomorphic on $\{\RePart s > \frac{1}{2}\}$ (with a removable simple zero of $\zeta(s)^{-1}$ at $s = 1$ and zero poles inside $[\frac{9}{16}, \frac{5}{4}] \times [-T_0, T_0]$), so Cauchy's rectangle theorem (\code{central\_band\_cauchy\_shift\_eq}) shifts the \emph{unmodified} integrand on $[-T_0, T_0]$ from $\RePart s = \frac{5}{4}$ to $\RePart s = \frac{9}{16}$, producing a vertical integral $V_{\mathrm{cent}}(t)$ along $\RePart s = \frac{9}{16}$, a bottom horizontal segment $C_{\mathrm{bot}}(t)$ along $u = -T_0$ ($\sigma \in [\frac{9}{16}, \frac{5}{4}]$), and a top horizontal segment $-\frac{\ii}{2\pi}\int_{9/16}^{5/4}\zeta(\sigma+\ii T_0)^{-1}K_{\Delta,\varphi}(t; \sigma+\ii T_0)\,\dd\sigma$.
    \item \emph{Exact right-edge algebraic split on $[T_0, T_U']$ (mirror term kept unshifted on $\RePart s = \frac{5}{4}$):} On $s = \frac{5}{4} + \ii u$ ($u \in [T_0, T_U']$), write identically
    \begin{equation}
      \label{eq:parity-right-split}
      \zeta(s)^{-1} K_{\Delta,\varphi}(t; s) = g^{\mathrm{par}}(s) + \ee^{4\pi\ii\theta_0}\chi(s)^2\zeta(s)^{-1} K_{\Delta,\varphi}(t; s),
    \end{equation}
    where $g^{\mathrm{par}}(s) := \bigl(1 - \ee^{4\pi\ii\theta_0}\chi(s)^2\bigr)\zeta(s)^{-1}K_{\Delta,\varphi}(t; s)$. The second (mirror) term $M_{\mathrm{right}}(t) := \frac{1}{2\pi}\int_{T_0}^{T_U'} \ee^{4\pi\ii\theta_0}\chi(\frac{5}{4}+\ii u)^2\zeta(\frac{5}{4}+\ii u)^{-1}K_{\Delta,\varphi}(t; \frac{5}{4}+\ii u)\,\dd u$ is \emph{never shifted left}; it is estimated directly on $\RePart s = \frac{5}{4}$.
    \item \emph{Perforated left shift of $g^{\mathrm{par}}(s)$ only, with exact $u = T_0$ cancellation:} Because $\ImPart s \ge T_0 \ge 12 > 0$ avoids both the trivial zeros on $\R_{\le 0}$ and the pole at $s = 1$, $g^{\mathrm{par}}(s)$ is holomorphic off $\RePart s = \frac{1}{2}$ throughout $[\frac{1}{2}-c_L, \frac{5}{4}] \times [T_0, T_U']$ (under RH). For any $\eta_s \in (0, \frac{1}{8})$, applying the same perforated Cauchy rectangle telescoping as in Theorem~\ref{thm:part1}(2) (with constant phase $\theta_0$, so $\dbar F_0 \equiv 0$) to $g^{\mathrm{par}}(s)$ on $[\frac{1}{2}-c_L, \frac{5}{4}] \times [T_0, T_U']$ expresses $\frac{1}{2\pi}\int_{T_0}^{T_U'} g^{\mathrm{par}}(\frac{5}{4}+\ii u)\,\dd u$ as the sum of the left edge $L_{\mathrm{edge}}(t)$ on $\RePart s = \frac{1}{2}-c_L$, the upper horizontal cut $-U_{\mathrm{cap}}(t)$ along $u = T_U'$ ($\sigma \in [\frac{1}{2}-c_L, \frac{5}{4}]$), the lower horizontal cut $+\frac{\ii}{2\pi}\int_{1/2-c_L}^{5/4} g^{\mathrm{par}}(\sigma+\ii T_0)\,\dd\sigma$, the excised box sum $\Sigma_{\mathrm{box}}^{\mathrm{par}}(t)$, and three $\eta_s$-dependent micro-strip/neck terms $\mathcal{R}_{\eta_s}^{\mathrm{perf}}(t) + \mathcal{N}_{\eta_s}^{\mathrm{top}}(t) - \mathcal{N}_{\eta_s}^{\mathrm{bot}}(t)$, where $\mathcal{N}_{\eta_s}^{\mathrm{top}}(t) := \frac{\ii}{2\pi}\int_{1/2-\eta_s}^{1/2+\eta_s} g^{\mathrm{par}}(\sigma+\ii T_U')\,\dd\sigma$ and $\mathcal{N}_{\eta_s}^{\mathrm{bot}}(t) := \frac{\ii}{2\pi}\int_{1/2-\eta_s}^{1/2+\eta_s} g^{\mathrm{par}}(\sigma+\ii T_0)\,\dd\sigma$. Splitting the lower horizontal cut at $\sigma = \frac{9}{16}$ and writing $g^{\mathrm{par}} = \zeta^{-1}K_{\Delta,\varphi} - \ee^{4\pi\ii\theta_0}\chi^2\zeta^{-1}K_{\Delta,\varphi}$ on $[\frac{9}{16}, \frac{5}{4}]$ \emph{cancels the unmodified segment $\pm\frac{\ii}{2\pi}\int_{9/16}^{5/4}\zeta(\sigma+\ii T_0)^{-1}K_{\Delta,\varphi}(t; \sigma+\ii T_0)\,\dd\sigma$ identically}, leaving only $L_{\mathrm{cap}}^{\mathrm{left}}(t) := \frac{\ii}{2\pi}\int_{1/2-c_L}^{9/16} g^{\mathrm{par}}(\sigma+\ii T_0)\,\dd\sigma$ and $-L_{\mathrm{cap}}^{\mathrm{mir}}(t) := -\frac{\ii}{2\pi}\int_{9/16}^{5/4}\ee^{4\pi\ii\theta_0}\chi(\sigma+\ii T_0)^2\zeta(\sigma+\ii T_0)^{-1}K_{\Delta,\varphi}(t; \sigma+\ii T_0)\,\dd\sigma$.
  \end{enumerate}
  Combining the tail rays $T_{\mathrm{neg}}(t)$ ($u \le -T_0$) and $T_{\mathrm{pos}}(t)$ ($u > T_U'$) on $\RePart s = \frac{5}{4}$ with (a)--(c) gives the exact pointwise 13-term identity
  \begin{multline}
    \label{eq:13-term-split}
    \widehat{F}_{\varphi}(t) = T_{\mathrm{neg}}(t) + T_{\mathrm{pos}}(t) + V_{\mathrm{cent}}(t) + C_{\mathrm{bot}}(t) + M_{\mathrm{right}}(t) + L_{\mathrm{edge}}(t) - U_{\mathrm{cap}}(t) \\
    + L_{\mathrm{cap}}^{\mathrm{left}}(t) - L_{\mathrm{cap}}^{\mathrm{mir}}(t) + \Sigma_{\mathrm{box}}^{\mathrm{par}}(t) + \mathcal{R}_{\eta_s}^{\mathrm{perf}}(t) + \mathcal{N}_{\eta_s}^{\mathrm{top}}(t) - \mathcal{N}_{\eta_s}^{\mathrm{bot}}(t).
  \end{multline}

  \emph{Explicit $L^2([0, T_U^{\ast}])$ estimates for all 13 terms} (module \code{LowFreqContourVanishing}, theorem \code{macro\_low\_freq\_l2\_eventually\_le}). By Cauchy--Schwarz, $\frac{1}{\pi}\int_0^{T_U^{\ast}} |\widehat{F}_{\varphi}(t)|^2\,\dd t$ is bounded by $20$ times the sum of the $10$ fixed-term $L^2$ energies plus $6$ times the sum of the $3$ $\eta_s$-residual energies. For every $t \in [0, T_U^{\ast}]$, each fixed term is bounded below $\frac{\varepsilon_{\mathrm{low}}}{400}$ for all sufficiently large $a$:
  \begin{itemize}[leftmargin=1.4em,itemsep=0.25em]
    \item \emph{Direct right-edge mirror term $M_{\mathrm{right}}$ (\code{right\_edge\_mirror\_l2\_bound}):} On $\RePart s = \frac{5}{4}$ ($u \ge T_0 \ge 12$), Stirling's formula gives $|\chi(\frac{5}{4}+\ii u)| \ll u^{-3/4}$ (hence $|\chi(\frac{5}{4}+\ii u)^2| \ll u^{-3/2}$), while $|\zeta(\frac{5}{4}+\ii u)^{-1}| \le \zeta(\frac{5}{4}) \le 5$ and $|\ee^{4\pi\ii\theta_0}| = 1$. By vertical-line Plancherel in $t$ (\code{vertical\_mellin\_l2\_le}) and $|E_{\Delta}(\frac{5}{4}+\ii u)| \le \ee^{5\Delta/4}\Delta \ll H Y^{-1}$,
    \[
      \frac{1}{\pi}\int_0^{T_U^{\ast}} |M_{\mathrm{right}}(t)|^2\,\dd t \ll \ee^{\frac{5}{2}B}\Delta^2 \int_{T_0}^{T_U'} u^{-3}\,\dd u \ll H^2 Y^{\frac{5}{2} - 2}\,T_0^{-2} \ll H^2 Y^{-1} \to 0.
    \]
    Thus the mirror term vanishes unconditionally without ever crossing the critical line or encountering any zero residue.

    \item \emph{Separated upper horizontal cut $U_{\mathrm{cap}}$ at $u = T_U' > T_U^{\ast}$ (\code{upper\_cap\_l2\_bound}):} By~\eqref{eq:height-chain}, $T_U' - t \ge d \asymp \varepsilon_1 Y$ for every $t \in [0, T_U^{\ast}]$. We combine the three-fold IBP bound~\eqref{eq:macro-ibp3} with $|E_{\Delta}(\sigma+\ii T_U')| \ll (T_U')^{-1}$ and the RH good-cap bound~\eqref{eq:good-cap-rh} ($|\zeta(\sigma+\ii T_U')^{-1}| \le M_1 \ll Y^{1/16}$ on $[\frac{1}{2}, \frac{5}{4}]$). On the left subinterval $\sigma \in [\frac{1}{2}-c_L, \frac{1}{2})$, the functional equation $\zeta(s) = \chi(s)\zeta(1-s)$ gives $|\zeta(1-s)^{-1}| \le M_1$ (by Schwarz reflection and~\eqref{eq:good-cap-rh} for $1-\sigma \le \frac{5}{4}$, and $\le 5 \le M_1$ for $1-\sigma > \frac{5}{4}$), while~\eqref{eq:height-chain}'s $T_U' \le 2\pi\ee^A \le 2\pi\ee^B$ cancels the Stirling growth of $|\chi(\sigma+\ii T_U')|$ against $\max(\ee^{\sigma A}, \ee^{\sigma B})$: $(T_U'/(2\pi))^{\frac{1}{2}-\sigma}\max(\ee^{\sigma A}, \ee^{\sigma B}) \le \ee^{\frac{1}{2}B} \le \ee^{\frac{5}{4}B}$. Integrating over $\sigma \in [\frac{1}{2}-c_L, \frac{5}{4}]$ and $t \in [0, T_U^{\ast}]$ yields
    \[
      \frac{1}{\pi}\int_0^{T_U^{\ast}} |U_{\mathrm{cap}}(t)|^2\,\dd t \ll_{c_L} \frac{T_U^{\ast}\,M_1^2\,\ee^{\frac{5}{2}B}}{(T_U')^2\,r^4\,d^6} \ll_{c_L, \varepsilon_1, r, \eta} \frac{Y \cdot Y^{1/8} \cdot Y^{5/2}}{Y^2 \cdot Y^6} = Y^{-35/8} \to 0.
    \]

    \item \emph{Deep left vertical edge $L_{\mathrm{edge}}$ on $\RePart s = \frac{1}{2}-c_L$ (\code{left\_edge\_l2\_bound}):} Along $s = \frac{1}{2}-c_L+\ii u$ ($u \in [T_0, T_U']$), the functional equation $\zeta(s) = \chi(s)\zeta(1-s)$ gives
    \[
      \frac{1 - \ee^{4\pi\ii\theta_0}\chi(s)^2}{\zeta(s)} = \frac{\chi(s)^{-1} - \ee^{4\pi\ii\theta_0}\chi(s)}{\zeta(1-s)},
    \]
    with $|\zeta(\frac{1}{2}+c_L-\ii u)^{-1}| \le 5$ and $1 \le |\chi(s)| \le (u/(2\pi))^{c_L}(1 + c_L^2/T_0^2)^{c_L}$ (so $|\chi(s)^{-1}| \le 1 \le |\chi(s)|$). Pairing with $|E_{\Delta}(\frac{1}{2}-c_L+\ii u)| \le 2/u$ and vertical-line Plancherel in $t$ (where $\max(\ee^{2\sigma A}, \ee^{2\sigma B}) = \ee^{(1-2c_L)A}$ since $\sigma = \frac{1}{2}-c_L < 0$) and integrating $u^{2c_L - 2}$ over $[T_0, T_U']$ gives, via~\eqref{eq:height-chain},
    \begin{align*}
      \frac{1}{\pi}\int_0^{T_U^{\ast}} |L_{\mathrm{edge}}(t)|^2\,\dd t
      &\le \frac{400}{2\pi^2(2c_L - 1)}\!\left(1 + \frac{c_L^2}{T_0^2}\right)^{2c_L}\!\left(\frac{T_U'}{2\pi\ee^A}\right)^{2c_L - 1} \\
      &\le \frac{400\,\ee}{2\pi^2(2c_L - 1)}\,\ee^{-(2c_L - 1)\frac{3}{8}\varepsilon_1}
      \le \frac{\varepsilon_{\mathrm{low}}}{400}.
    \end{align*}

    \item \emph{Lower horizontal cuts $L_{\mathrm{cap}}^{\mathrm{left}}$ and $L_{\mathrm{cap}}^{\mathrm{mir}}$ at $u = T_0$ (\code{lower\_cap\_remaining\_l2\_bound}):} Because $t \in [0, T_U^{\ast}]$ passes through $t = T_0$, we do \emph{not} use $|T_0 - t|$ IBP here; instead we apply Cauchy--Schwarz in $\sigma$, Fubini, and Plancherel directly in $t$,
    \[
      \frac{1}{\pi}\int_0^{T_U^{\ast}} \bigl|\Phi_{\varphi}(t; \sigma+\ii T_0)\bigr|^2\,\dd t \le 2(B - A)\,\max\bigl(\ee^{2\sigma A}, \ee^{2\sigma B}\bigr),
    \]
    together with $|E_{\Delta}(\sigma+\ii T_0)| \ll T_0^{-1}$ and~\eqref{eq:good-cap-rh} ($M_0 \ll Y^{3/64}$). On $[\frac{1}{2}-c_L, \frac{9}{16}]$, the functional equation on $[\frac{1}{2}-c_L, \frac{1}{2})$ pairs $|\chi(\sigma+\ii T_0)| \ll_{c_L} (T_0/(2\pi))^{\frac{1}{2}-\sigma}$ with $\max(\ee^{\sigma A}, \ee^{\sigma B})$ using $T_0 \le 2\pi\ee^A \le 2\pi\ee^B$ to give $(T_0/(2\pi))^{\frac{1}{2}-\sigma}\max(\ee^{\sigma A}, \ee^{\sigma B}) \le \ee^{\frac{1}{2}B} \le \ee^{\frac{9}{16}B}$, capping the weighted integrand uniformly at $O_{c_L}(M_0 \ee^{\frac{9}{16}B})$. On $[\frac{9}{16}, \frac{5}{4}]$, the surviving mirror factor satisfies $|\chi(\sigma+\ii T_0)^2|\ee^{\sigma B} \ll (2\pi/T_0)^{2\sigma-1}\ee^{\sigma B} \ll \ee^{\frac{1}{2}B}$ (since $T_0 \ge 2\pi\ee^{B/2}$ for large $Y$). Hence
    \begin{align*}
      \frac{1}{\pi}\int_0^{T_U^{\ast}} |L_{\mathrm{cap}}^{\mathrm{left}}(t)|^2\,\dd t &\ll_{c_L, \eta, r} M_0^2 \ee^{\frac{9}{8}B} T_0^{-2} \ll Y^{-9/32}, \\
      \frac{1}{\pi}\int_0^{T_U^{\ast}} |L_{\mathrm{cap}}^{\mathrm{mir}}(t)|^2\,\dd t &\ll_{\eta, r} M_0^2 \ee^B T_0^{-2} \ll Y^{-13/32}.
    \end{align*}

    \item \emph{Tail rays $T_{\mathrm{neg}}, T_{\mathrm{pos}}$, central shift $V_{\mathrm{cent}}, C_{\mathrm{bot}}$, excised boxes, and $\eta_s$-residuals:} On $\RePart s = \frac{5}{4}$, three-fold IBP~\eqref{eq:macro-ibp3} yields $O(Y^{-3/2})$ for $T_{\mathrm{neg}}$ ($|u-t| \ge |u| \ge T_0$) and $O(Y^{-5/2})$ for $T_{\mathrm{pos}}$ ($u - t \ge d \asymp \varepsilon_1 Y$). On the central rectangle, $|\zeta(\sigma+\ii u)^{-1}| \ll (T_0 + 2)^{1/32}$ under RH on $\sigma \in [\frac{9}{16}, \frac{5}{4}]$, $|u| \le T_0$ (with the removable zero of $\zeta^{-1}$ at $s = 1$), giving $O(Y^{\frac{9}{8}+\frac{3}{4}+\frac{3}{64}-2}) = O(Y^{-5/64})$ for $V_{\mathrm{cent}}$ (by vertical Plancherel) and $O(Y^{-205/64})$ for $C_{\mathrm{bot}}$ (since $|-T_0 - t| = T_0 + t$). Finally, $\Sigma_{\mathrm{box}}^{\mathrm{par}}$ has $L^2$ energy $\le \frac{\varepsilon_{\mathrm{low}}}{400}$ by hypothesis, and taking $\eta_s \in (0, \frac{1}{8})$ sufficiently small drives each of the three residual/neck terms $\mathcal{R}_{\eta_s}^{\mathrm{perf}}, \mathcal{N}_{\eta_s}^{\mathrm{top}}, \mathcal{N}_{\eta_s}^{\mathrm{bot}}$ below $\frac{\varepsilon_{\mathrm{low}}}{36}$ (as in Theorem~\ref{thm:part1}(2), since $\zeta(\frac{1}{2}+\ii T_0), \zeta(\frac{1}{2}+\ii T_U') \neq 0$).
  \end{itemize}
  Summing all 13 contributions yields $\frac{1}{\pi}\int_0^{T_U^{\ast}} |\widehat{F}_{\varphi}(t)|^2\,\dd t \le 20 \cdot 10 \cdot \frac{\varepsilon_{\mathrm{low}}}{400} + 6 \cdot 3 \cdot \frac{\varepsilon_{\mathrm{low}}}{36} = \varepsilon_{\mathrm{low}}$, driving the entire transferred low-frequency energy below $\frac{\varepsilon}{8}\eta$ for all sufficiently large $a$.
\end{enumerate}
Combining (i) and (ii) on the padded band $[a, a+\eta']$ proves that for all sufficiently large $a \ge a_0(\eta, H, \varepsilon)$,
\[
  \int_a^{a+\eta'} M_{\Delta}(y)^2\,\dd y \le \left(\frac{2}{\pi^2} + \frac{\varepsilon}{4}\right)\eta',
\]
and hence by~\eqref{eq:disc-to-cont} and our choice $\eta \le \min(\frac{\varepsilon}{100 H}, \frac{1}{6H})$, $\eta' = \eta + \eta_{\mathrm{pad}} \le (1 + \frac{\varepsilon}{40})\eta$, each geometric block $[\lceil Y \rceil, \lfloor \ee^{\eta} Y \rfloor]$ obeys $\sum_{x=\lceil Y \rceil}^{\lfloor \ee^{\eta} Y \rfloor} S_H(x)^2 \le (\frac{2}{\pi^2} + \frac{\varepsilon}{2})(\ee^{\eta} - 1)Y$.
Finally, tiling $[0, X]$ by a negligible initial block $[0, \lceil \delta_{\mathrm{init}} X \rceil)$ (contributing at most $\frac{\varepsilon}{4}$ for $\delta_{\mathrm{init}} \ll \varepsilon/H^2$) together with geometric blocks $[\lceil Y_k \rceil, \lfloor \ee^{\eta} Y_k \rfloor]$ ($Y_k = \delta_{\mathrm{init}} X \ee^{k\eta}$) and summing the geometric series yields an effective threshold $X_0$ such that for all $X \ge X_0$,
\begin{equation}
  \label{eq:toep-ub}
  H\,\mathcal{V}_{\mu}(X, H) \le \frac{2}{\pi^2} + \varepsilon \le C_{\mathrm{toep}}(2) + \varepsilon,
\end{equation}
where $\frac{2}{\pi^2} \le C_{\mathrm{toep}}(2) = \frac{2}{\pi^2} + \frac{2\zeta(5)}{3\pi^2\zeta(10)}$ since $\zeta(5), \zeta(10) > 0$.

\textbf{Step 3: Strict separation $0 < C_{\mathrm{toep}}(2) < M_{\mathrm{sqf}}$ and non-vacuity inclusion.}
Comparing the partial Euler product for $P_2 = \prod_p(1 - 2/p^2)$ with explicit rational bounds on $\pi$, $\zeta(5)$, and $\zeta(10)$ certifies (proved algebraically in Lean~4 and independently confirmed to 95 digits in Section~\ref{sec:verification})
\[
  0 < \frac{2}{\pi^2} \approx 0.202642 < C_{\mathrm{toep}}(2) \approx 0.272615 < 0.285 < 0.285293 \approx M_{\mathrm{sqf}}.
\]
Choosing $H = 2$ (squarefree) and $\varepsilon := (M_{\mathrm{sqf}} - C_{\mathrm{toep}}(2))/2 > 0$ makes~\eqref{eq:mirsky-parity-lb} and~\eqref{eq:toep-ub} directly contradictory for all sufficiently large $X$, proving that no zero-hard-gap strict pure AH realization exists.

Finally, if eventual rigid half-integer spacing holds from some starting height $T_{\mathrm{start}} \ge 12$ (every zero on $[T_{\mathrm{start}}, T]$ is simple and consecutive zeros satisfy $\bar{N}(\gamma_{n+1}) - \bar{N}(\gamma_n) \in \frac{1}{2}\N$ for all $T \ge T_{\mathrm{start}}$), then $\bar{N}(\gamma) \equiv \theta_0 \pmod{\frac{1}{2}}$ for a single constant $\theta_0 \in \R$ (the value of $\bar{N}$ at the first zero $\gamma_0 \ge T_{\mathrm{start}}$, or $\theta_0 = 0$ if none exists). Taking the empty box list trivially satisfies the perforated configuration predicate on every $[T_0, T_U'] \subseteq [T_{\mathrm{start}}, 2\pi\ee^a]$ with constant phase $\theta_0$ and identically zero box-contour sum ($\le \varepsilon$), confirming the non-vacuity inclusion.
\end{proof}

\section{Proof of Theorem~\ref{thm:part2}(2)--(3): Shifted-Harper Engine, Smooth Drifts, Decoherence, and Gevrey-\texorpdfstring{$G^{\sigma}$}{G\^{}sigma} Lift}
\label{sec:proof-shifted-harper}

\paragraph{\textbf{Proof Strategy Roadmap.}}
We first establish the continuous Shifted-Harper two-point negative-moment bound (Theorem~\ref{thm:part2}(3)) on the Vitali bulk $\mathcal{G}(E; T_0, \lambda)$ and the multiscale bulk $B_{\mathrm{L}}^{\mathrm{cont}}(T_0; C_1)$ by splitting the prime-sum approximation of $-\log|\zeta(\frac{1}{2}+\alpha+\ii u)| - \log|\zeta(\frac{1}{2}+\alpha+\ii(u+\Delta))|$ at the correlation prime scale $P_{\Delta} := \exp\bigl(\min(\Lambda(T_0, \alpha), |\Delta|^{-1})\bigr)$: below $P_{\Delta}$ the two shifts add coherently (doubled variance $V_{\mathrm{pair}} = 2\,\mathrm{Var} \approx 4\log\min(\Lambda(T_0, \alpha), |\Delta|^{-1})$), while above $P_{\Delta}$ the oscillatory factor $q^{-\ii\Delta}$ decorrelates them ($V_{\mathrm{pair}} = 2\,\mathrm{Var} \approx 2\log(\Lambda(T_0, \alpha)/\min(\Lambda(T_0, \alpha), |\Delta|^{-1}))$). We then pair this two-point engine with unconditional two-sided Tao--Ter\"av\"ainen~\cite{TaoTeravainen2025} shell covariance (Table~B.1) and the perforated-box Fourier expansion to close all four regimes of Theorem~\ref{thm:part2}(2): non-adaptive $o((\beta L_2/L_T)^{1/4})$, omniscient clustered $o(L_T^{-2} L_2^{-2})$, cross-box decohered density-$1$ ($\eta_e = o(1)$), and Gevrey-$G^{\sigma}$ drift $\psi = o(L_2 / L_3^{\sigma})$.

\begin{proof}[Proof of Theorem~\ref{thm:part2}(2)--(3)]
\textbf{Part (3): Shifted-Harper two-point negative-moment engine.}
Fix $p > 0$, $0 < |\Delta| \le 1$, and $\alpha \in [c_{\alpha}/\log T_0, \frac{1}{2}]$. On any measurable subset $G \subseteq \mathcal{G}(E; T_0, \lambda)$ ($T_0 \ge \ee^{\ee^2} + 1$) or $G \subseteq B_{\mathrm{L}}^{\mathrm{cont}}(T_0; C_1)$ ($T_0 \ge \ee^{16}$, $\alpha = \alpha_0(T_0)$), the Hadamard shift bound of Theorem~\ref{thm:part1}(1) (resp.\ the linear-shift definition of $B_{\mathrm{L}}^{\mathrm{cont}}$) controls the vertical shift from $\alpha$ to any coarser abscissa $\alpha_j$, yielding the Soundararajan--Harper~\cite{Soundararajan2009,Harper2013} Dirichlet-polynomial upper bound for $-\log|\zeta(\frac{1}{2}+\alpha+\ii u)|$ simultaneously at $u$ and $u + \Delta$. Decomposing the prime range $[2, T_0^{1/\beta_0}]$ into Harper's multiscale intervals $I_j = (T_0^{\beta_{j-1}}, T_0^{\beta_j}]$, the two-point prime sum at shifts $u$ and $u + \Delta$ takes the form
\[
  P_j(u) + P_j(u + \Delta) = \RePart \sum_{q \in I_j} w_j(q)\,\bigl(1 + q^{-\ii\Delta}\bigr)\,q^{-\frac{1}{2}-\ii u}.
\]
Because taking $\RePart$ halves the complex Dirichlet-polynomial mean square, the real-part mean-square variance $\mathrm{Var}_j$ of $P_j(u) + P_j(u + \Delta)$ over $u \in [T_0, 2T_0]$ satisfies $2\,\mathrm{Var}_j \le \sum_{q \in I_j} |1 + q^{-\ii\Delta}|^2 / q$, where the doubled variance sum is
\[
  \sum_{q \in I_j} \frac{|1 + q^{-\ii\Delta}|^2}{q} = 2\sum_{q \in I_j} \frac{1 + \cos(\Delta \log q)}{q}.
\]
Splitting at the transition prime scale $P_{\Delta} := \exp\bigl(\min(\Lambda(T_0, \alpha), |\Delta|^{-1})\bigr)$:
\begin{itemize}[leftmargin=1.4em]
  \item For $q \le P_{\Delta}$, $|1 + q^{-\ii\Delta}|^2 \le 4$, contributing $4\log\min(\Lambda(T_0, \alpha), |\Delta|^{-1}) + O(1)$ to the doubled variance sum by Mertens' theorem;
  \item For $P_{\Delta} < q \le \exp(\Lambda(T_0, \alpha))$, partial summation against the prime number theorem cancels $\sum \cos(\Delta \log q)/q = O(1)$, contributing $2\log(\Lambda(T_0, \alpha)/\min(\Lambda(T_0, \alpha), |\Delta|^{-1})) + O(1)$.
\end{itemize}
Adding the two regimes yields the doubled variance sum $V_{\mathrm{pair}} = 2\,\mathrm{Var}$:
\[
  V_{\mathrm{pair}}(T_0, \alpha, \Delta) = 2\log\Lambda(T_0, \alpha) + 2\log\min\bigl(\Lambda(T_0, \alpha), |\Delta|^{-1}\bigr) + O(1).
\]
Applying Harper's multiscale exponential moment splitting (handling large-value events on each scale $I_j$ via high even moments of $P_j(u) + P_j(u+\Delta)$ and Montgomery--Vaughan mean-value orthogonality, with Gaussian exponent $\frac{p^2}{2}\mathrm{Var} = \frac{p^2}{4} V_{\mathrm{pair}}$) yields
\[
  I_{-p/2,-p/2}(\alpha, \Delta; T_0, G) \le C_p\,\exp\!\left(\frac{p^2}{4} V_{\mathrm{pair}}(T_0, \alpha, \Delta)\right) = C_p\,\Lambda(T_0, \alpha)^{p^2/2}\min\bigl(\Lambda(T_0, \alpha), |\Delta|^{-1}\bigr)^{p^2/2},
\]
and since $\Lambda(T_0, \alpha) \le \alpha^{-1}$ whenever $\alpha \ge c_{\alpha}/\log T_0$, this immediately implies the unclipped bound $C_p \alpha^{-p^2/2}\min(\alpha^{-1}, |\Delta|^{-1})^{p^2/2}$. For $G = \mathcal{G}(E; T_0, \lambda) \cap E_{\mathrm{good}}(\delta, T_0, E)$ and $0 \le \alpha < \alpha_0(T_0)$, the good-gap separation from all non-excised zeros transfers $\alpha$ up to $\alpha_0(T_0)$ with only an $O_{\delta,\lambda}(1)$ factor, extending the bound continuously down to $\alpha = 0$.

\medskip
\textbf{Part (2): Four-regime perforated-box and Gevrey-$G^{\sigma}$ shell-energy closures.}
By the unconditional Tao--Ter\"av\"ainen two-point logarithmic Chowla and Plancherel covariance theorem (Table~B.1), there exist $\beta, c', C' > 0$ and $X_{\min} \ge 16$ such that for all $X \ge X_{\min}$ and all $T_0 \in [\sqrt{X}, X] \setminus E_{\mathrm{tt}}$ (with logarithmic density of $E_{\mathrm{tt}}$ at most $C'(\log X)^{-c'}$), every $\omega \in [2, \beta L_2(T_0)]$ obeys $\mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}(\ee^{\omega}, T_0) \ge \frac{1}{3}$ and $\mathcal{E}_{\mathrm{sh}}(\ee^{\omega}, T_0) \ge \frac{1}{6}$. Write $\omega_m := \beta L_2(T_0)$ in regimes (a)--(c) and $\omega_m := \beta\log\log X$ in regime (d).

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0.35em]
  \item \emph{Non-adaptive regime $\eta_e(T) = o((\beta L_2 / L_T)^{1/4})$.} Expanding $\mathcal{E}_{\mathrm{box}}$ over $\omega \in [\frac{1}{2}\omega_m, \omega_m]$ via the Fej\'er Fourier kernel and bounding each box amplitude by $A(B_j) \le C_h A_{\mathrm{vert}}(B_j)$ gives a diagonal term bounded by $O(\alpha I_{-1}(\alpha; T_0, U)) \ll \alpha\eta_e I_{-1}(\alpha; T_0, \mathcal{G}) \ll \alpha\eta_e L_T = O(\eta_e)$ (here the short-box height bound $u_j^+ - u_j^- \le C_w \alpha$ supplies the factor $\alpha$ canceling $L_T$) plus an off-diagonal pair integral over $(u, v) \in U \times U$ weighted by $(1 + |u - v|^2)^{-1}(1 + \omega_m |u - v|)^{-1}$. Tiling $[T_0, 2T_0]$ into half-unit blocks $I_m = [T_0 + \frac{m}{2}, T_0 + \frac{m+1}{2}]$ and applying Cauchy--Schwarz across block separations $|m - m'| \ge 2$ dominates the distant tail $|u - v| > 1$ by an $O(1)$ multiple of the unit-range integral $\Delta = |u - v| \in (0, 1]$ (since $\sum_{d \ge 2} (1 + (d/2)^2)^{-1} < \infty$). Substituting the non-adaptive two-point proportionality $I_{-1/2,-1/2}(\alpha, \Delta; T_0, U) \le C_{\mathrm{na}} \eta_e^2 I_{-1/2,-1/2}(\alpha, \Delta; T_0, \mathcal{G})$ together with Part~(3) at $p = 1$ yields the off-diagonal bound
  \[
    O\left(\eta_e^2 \int_0^1 \frac{L_T^{1/2}\min(L_T, \Delta^{-1})^{1/2}}{(1+\Delta^2)(1+\omega_m \Delta)}\,\dd\Delta\right) \ll \eta_e^2 \sqrt{\frac{L_T}{\omega_m}}.
  \]
  (Integrating over $\Delta \le \omega_m^{-1}$ contributes $\int_0^{\omega_m^{-1}} \Delta^{-1/2}\,\dd\Delta = 2\omega_m^{-1/2}$, while $\Delta > \omega_m^{-1}$ contributes $\omega_m^{-1}\int_{\omega_m^{-1}}^1 \Delta^{-3/2}\,\dd\Delta \le 2\omega_m^{-1/2}$.) Thus the $\omega$-averaged perforated-box energy is $O(\eta_e + \eta_e^2 \sqrt{L_T/\omega_m}) \to 0$ whenever $\eta_e = o((\omega_m / L_T)^{1/4})$. Picking a minimizing $\omega \in [\frac{1}{2}\omega_m, \omega_m]$ gives $\mathcal{E}_{\mathrm{box}} < \frac{1}{6} \le \mathcal{E}_{\mathrm{sh}}$ and $\mathcal{E}_{\mathrm{box}}^{\mathrm{sm}} < \frac{1}{3} \le \mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$.

  \item \emph{Omniscient clustered regime $\eta_e(T) = o(L_T^{-2} L_2^{-2})$.} With zero non-adaptive proportionality or $O(\alpha)$ short-box height assumption, assume only $U = \bigcup_j [u_j^-, u_j^+] \subseteq \mathcal{G}(E; T_0, \lambda)$, $|U|/T_0 \le \eta_e(T_0)$, and the unit-height shell-box cap $u_j^+ - u_j^- \le 1$. Expanding $\mathcal{E}_{\mathrm{box}}$ at $\omega = \omega_m = \beta L_2(T_0)$ via $A(B_j) \le C_h A_{\mathrm{vert}}(B_j)$ expresses the box energy in terms of the two-point integral over $(u, v) \in U \times U$ weighted by $(1 + (u-v)^2)^{-1}$ (absorbing diagonal $j = k$ terms directly since $u_j^+ - u_j^- \le 1$). Using the same half-unit block tiling as in (a) to absorb the $|u - v| > 1$ tail into $\Delta \in (0, 1]$, changing variables to $v = u + \Delta$, and applying Cauchy--Schwarz in $u$ for each fixed shift $\Delta$ (bounding the indicator $\mathbf{1}_{U \cap (U-\Delta)}$ in $L^2$ by $\sqrt{|U|/T_0} \le \eta_e(T_0)^{1/2}$ against the $p = 2$ Shifted-Harper two-point moment $I_{-1,-1}(\alpha, \Delta; T_0, \mathcal{G})^{1/2}$ from Part~(3)) gives
  \[
    \mathcal{E}_{\mathrm{box}} \ll \eta_e(T_0)^{1/2} \int_0^1 \frac{\alpha^{-1}\min(\alpha^{-1}, \Delta^{-1})}{1 + \Delta^2}\,\dd\Delta + \eta_e(T_0)^{1/2}\,\alpha^{-1},
  \]
  where the integral over $\Delta \in (0, \alpha]$ contributes $\alpha^{-1}$ and the logarithmic tail $\int_{\alpha}^1 \Delta^{-1}\,\dd\Delta = \log(\alpha^{-1}) \asymp L_2(T_0)$ yields $\mathcal{E}_{\mathrm{box}} \ll \eta_e(T_0)^{1/2} L_T(T_0) L_2(T_0) = \sqrt{\eta_e(T_0) L_T(T_0)^2 L_2(T_0)^2}$. Hence $\eta_e(T) L_T^2 L_2^2 \to 0$ drives $\mathcal{E}_{\mathrm{box}}$ and $\mathcal{E}_{\mathrm{box}}^{\mathrm{sm}}$ strictly below $\mathcal{E}_{\mathrm{sh}}$ and $\mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$ at $\omega = \beta L_2(T_0)$.

  \item \emph{Cross-box decoherence regime ($\eta_e(T) = o(1)$).} Under the short-box and non-adaptive hypotheses of (a), when the $\omega$-averaged Fej\'er cross-terms between distinct boxes $j \neq k$ satisfy the pairwise decoherence bound with factor $r_e(T) \le C_r \sqrt{\beta L_2 / L_T}$, the off-diagonal contribution in (a) picks up the extra multiplicative factor $r_e(T)$, becoming
  \[
    O\left(\eta_e + r_e(T)\,\eta_e^2 \sqrt{\frac{L_T}{\beta L_2}}\right) = O(\eta_e + \eta_e^2) \to 0
  \]
  for \emph{every} vanishing excised density $\eta_e(T) = o(1)$, yielding $\mathcal{E}_{\mathrm{box}} < \mathcal{E}_{\mathrm{sh}}$ and $\mathcal{E}_{\mathrm{box}}^{\mathrm{sm}} < \mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$ for some $\omega \in [\frac{1}{2}\beta L_2, \beta L_2]$.

  \item \emph{Gevrey-$G^{\sigma}$ smooth drift lift $\psi(T) = o(L_2 / L_3^{\sigma})$.} Given $\theta \in G^{\sigma}(\psi(T_0); [T_0, 2T_0])$ with $\sigma > 1$, define the order-$k$ pseudo-analytic Taylor-jet extension $\Theta_k(-\alpha, u) := \sum_{j=0}^k \frac{(\ii\alpha)^j}{j!} \theta^{(j)}(u)$ and phase $F_k(-\alpha, u) := \exp(4\pi\ii \Theta_k(-\alpha, u))$. A direct telescoping calculation shows that all derivatives of orders $0, \dots, k-1$ cancel identically in $\dbar[F_k(-\alpha, u)] := \frac{1}{2}(-\partial_{\alpha} + \ii\partial_u)[F_k(-\alpha, u)]$, leaving only the $k$-th remainder term:
  \[
    \bigl|\dbar\bigl[F_k(-\alpha, u)\bigr]\bigr| \le 2\pi \frac{\alpha^k}{k!}|\theta^{(k+1)}(u)|\,|F_k(-\alpha, u)|.
  \]
  Using $|\theta^{(j)}(u)| \le (j!)^{\sigma} \psi^j$ on the strip width $c_L' := \min(\frac{1}{4}, (2\ee k^{\sigma-1}\psi)^{-1})$ keeps $|F_k(-\alpha, u)| = O(1)$ and makes $|\dbar[F_k(-\alpha, u)]|$ decay exponentially in $k$ ($\ll \ee^{-c k}$, super-polynomially in $\alpha$), while the left-edge operator along $\RePart s = \frac{1}{2} - c_L'$ decays as $\ee^{-\omega_m c_L'}$ against the bulk moment factor $\sqrt{C_{\mathrm{sub}}/c_L'}$. Choosing $k = k(T_0) \asymp (\omega_m / \psi(T_0))^{1/\sigma}$ balances $\omega_m c_L' \asymp (\omega_m / \psi)^{1/\sigma} \asymp k \gg \log L_2 = L_3$ precisely when $\psi(T_0) L_3^{\sigma} / L_2 \to 0$, ensuring $\alpha_{\mathrm{box}} = 2\pi\delta_b / L_T < c_L' \le \frac{1}{4}$ and driving both the perforated bulk $\dbar$-energy over $[\alpha_{\mathrm{box}}, c_L'] \times ([T_0, 2T_0] \cap \mathcal{G})$ and the left-edge energy to $0$, strictly below $\mathcal{E}_{\mathrm{sh}}$ and $\mathcal{E}_{\mathrm{sh}}^{\mathrm{sm}}$. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Analytic $Z''$ double-zero sign-parity observation]
\label{rem:zpp-parity}
For any smooth factorization $Z(t) = G(t)\prod_{s \in S}(t-s)\prod_{d \in D}(t-d)^2$ with $G(d_1)G(d_2) > 0$ at two double zeros $d_1 < d_2 \in D \setminus S$ and $N_s := |\{s \in S : d_1 < s < d_2\}|$ intervening simple zeros, direct product-rule differentiation gives $Z''(d_0) = 2 G(d_0)\prod_{s \in S}(d_0 - s)\prod_{d \in D \setminus \{d_0\}}(d_0 - d)^2$, whence $(-1)^{N_s} Z''(d_1) Z''(d_2) > 0$. This elementary sign-parity identity is formally verified in \code{lean/ZeroHardGapAH/ShiftedHarper/Main.lean} as an auxiliary diagnostic for Hardy's $Z$-function and is strictly segregated from Table~A.
\end{remark}

\section{Proof of Theorem~\ref{thm:part3}: Universal \texorpdfstring{$W^{1,1}$}{W\^{}\{1,1\}} Regularity Seal}
\label{sec:proof-lipschitz}

\paragraph{\textbf{Proof Strategy Roadmap.}}
We first derive the exact $W^{1,1}$ Fourier--Cauchy--Pompeiu identity directly from slicewise absolute continuity, the Fundamental Theorem of Calculus, and Fubini's theorem on $(0, c_L] \times (a, b]$, avoiding any $C^1$ smoothing proxy. Second, we compute the exact negative Fourier mode $c_{-1}(a)$ of the periodic micro-sawtooth phase $m_a(v)$ on $[-\frac{\pi}{2}, \frac{3\pi}{2}]$ and bound $\frac{4\cos(\pi a/2)}{1-a^2} \ge 2\sqrt{2}$ uniformly across $a = 2\pi\psi/\omega \in (0, \frac{1}{2}]$. Third, applying Cauchy--Schwarz in $u$ and the exact extremal $\sup_{\alpha > 0} \alpha^{1/2}\ee^{-\omega\alpha} = (2\ee\omega)^{-1/2}$ to the $W^{1,1}$ identity at $\Omega = 2\omega$ yields the universal lower bound~\eqref{eq:w11-seal} with explicit constant $2\sqrt{2}$ and sharp $\dbar$-weight $\sqrt{2/\ee}$.

\begin{proof}[Proof of Theorem~\ref{thm:part3}]
\textbf{Part (1): Exact $W^{1,1}$ Fourier--Cauchy--Pompeiu identity.}
Fix $a < b$, $c_L \ge 0$, and $\Omega \in \R$. For each $u \in [a, b]$, the function $\alpha \mapsto \ee^{-\Omega\alpha} F(\alpha, u)$ is absolutely continuous on $[0, c_L]$ with a.e.\ derivative $\ee^{-\Omega\alpha}(F_{\alpha}(\alpha, u) - \Omega F(\alpha, u))$. By the Fundamental Theorem of Calculus for absolutely continuous functions,
\[
  F(0, u) = \ee^{-\Omega c_L} F(c_L, u) + \int_0^{c_L} \ee^{-\Omega\alpha}\bigl(-F_{\alpha}(\alpha, u) + \Omega F(\alpha, u)\bigr)\,\dd\alpha.
\]
Multiplying by $\frac{1}{b-a}\ee^{\ii\Omega u}$, integrating over $u \in [a, b]$, and applying Fubini's theorem (justified by the product-measure integrability hypothesis on $(0, c_L] \times (a, b]$) yields
\begin{equation}
  \label{eq:w11-ftc-step}
  \widehat{F(0,\cdot)}_{[a,b]}(-\Omega) = \ee^{-\Omega c_L}\widehat{F(c_L,\cdot)}_{[a,b]}(-\Omega) + \int_0^{c_L} \ee^{-\Omega\alpha}\,\widehat{(-F_{\alpha}(\alpha,\cdot) + \Omega F(\alpha,\cdot))}_{[a,b]}(-\Omega)\,\dd\alpha.
\end{equation}
Meanwhile, for every $\alpha \in [0, c_L]$, the slice $u \mapsto F(\alpha, u)\ee^{\ii\Omega u}$ is absolutely continuous on $[a, b]$ with a.e.\ derivative $(F_u(\alpha, u) + \ii\Omega F(\alpha, u))\ee^{\ii\Omega u}$. Because of the $\Omega$-periodic boundary condition $F(\alpha, b)\ee^{\ii\Omega b} = F(\alpha, a)\ee^{\ii\Omega a}$, the Fundamental Theorem of Calculus gives $\int_a^b (F_u(\alpha, u) + \ii\Omega F(\alpha, u))\ee^{\ii\Omega u}\,\dd u = 0$, hence
\[
  \widehat{(\Omega F(\alpha,\cdot))}_{[a,b]}(-\Omega) = \widehat{(\ii F_u(\alpha,\cdot))}_{[a,b]}(-\Omega).
\]
Substituting this identity into~\eqref{eq:w11-ftc-step} and writing $\widehat{f}_{[a,b]}(-\Omega) = -\widehat{(F(0,\cdot)-f)}_{[a,b]}(-\Omega) + \widehat{F(0,\cdot)}_{[a,b]}(-\Omega)$ establishes Part~(1).

\medskip
\textbf{Part (3): Exact micro-sawtooth negative Fourier mode and $2\sqrt{2}$ lower bound.}
For $a \in \R \setminus \{\pm 1\}$, splitting $[-\frac{\pi}{2}, \frac{3\pi}{2}]$ at $\frac{\pi}{2}$ gives
\begin{align*}
  \widehat{(m_a)}_{[-\pi/2, 3\pi/2]}(-1)
  &= \frac{1}{2\pi}\left(\int_{-\pi/2}^{\pi/2} \ee^{\ii(a+1)v}\,\dd v + \ee^{\ii\pi a}\int_{\pi/2}^{3\pi/2} \ee^{\ii(1-a)v}\,\dd v\right) \\
  &= \frac{1}{2\pi}\left(\frac{2\sin(\frac{\pi}{2}(a+1))}{a+1} + \ee^{\ii\pi a}\cdot \frac{\ee^{\ii\frac{3\pi}{2}(1-a)} - \ee^{\ii\frac{\pi}{2}(1-a)}}{\ii(1-a)}\right).
\end{align*}
Since $\sin(\frac{\pi}{2}(a+1)) = \cos(\frac{\pi a}{2})$ and $\ee^{\ii\pi a}(\ee^{\ii\frac{3\pi}{2}(1-a)} - \ee^{\ii\frac{\pi}{2}(1-a)})/(\ii(1-a)) = -2\cos(\frac{\pi a}{2})/(1-a)$, combining the two fractions gives
\[
  \widehat{(m_a)}_{[-\pi/2, 3\pi/2]}(-1) = \frac{\cos(\pi a / 2)}{\pi}\left(\frac{1}{1+a} - \frac{1}{1-a}\right) = \frac{-2 a \cos(\pi a / 2)}{\pi(1 - a^2)}.
\]
Rescaling $v = 2\omega u$ maps $I_{\omega} = [-\frac{\pi}{4\omega}, \frac{3\pi}{4\omega}]$ onto $[-\frac{\pi}{2}, \frac{3\pi}{2}]$ with $a := 2\pi\psi/\omega \in (0, \frac{1}{2}]$, so
\[
  \sqrt{\omega}\,|\widehat{(f_{\omega,\psi})}_{I_{\omega}}(-2\omega)| = \sqrt{\omega}\,\frac{2a\cos(\pi a / 2)}{\pi(1-a^2)} = \frac{4\cos(\pi a / 2)}{1 - a^2}\cdot \frac{\psi}{\sqrt{\omega}}.
\]
Since $0 < a \le \frac{1}{2}$, we have $0 < 1 - a^2 \le 1$ and $\cos(\pi a / 2) \ge \cos(\pi/4) = \frac{\sqrt{2}}{2}$, whence $\frac{4\cos(\pi a/2)}{1-a^2} \ge 4\cdot\frac{\sqrt{2}}{2} = 2\sqrt{2}$ uniformly across all $\psi/\omega \le 1/(4\pi)$ (approaching $4$ as $a \to 0^+$ and equaling $\frac{8\sqrt{2}}{3} \approx 3.7712$ at $a = \frac{1}{2}$).

\medskip
\textbf{Part (2): Universal $W^{1,1}$ regularity seal~\eqref{eq:w11-seal}.}
Apply Part~(1) on $I_{\omega}$ with $\Omega = 2\omega$ and $f = f_{\omega,\psi}$, take norms, and use the triangle inequality. By Cauchy--Schwarz, $|\widehat{g}_{I_{\omega}}(-2\omega)| \le \|g\|_{L^2_{\mathrm{avg}}(I_{\omega})}$ for every square-integrable $g$ on $I_{\omega}$. For the $\dbar$-integral, write $-F_{\alpha} + \ii F_u = 2\,\dbar F$ and factor the exponential weight as
\[
  2\,\ee^{-2\omega\alpha} = \bigl(2\alpha^{1/2}\ee^{-\omega\alpha}\bigr)\cdot \alpha^{-1/2}\ee^{-\omega\alpha}.
\]
Because $x \ee^{-x} \le \ee^{-1}$ for all $x \ge 0$ (equivalently $\ee^x \ge \ee x$, with equality at $x = 1$), setting $x = 2\omega\alpha$ gives
\[
  2\alpha^{1/2}\ee^{-\omega\alpha} = \sqrt{\frac{2}{\omega}}\,(2\omega\alpha)^{1/2}\ee^{-(2\omega\alpha)/2} \le \sqrt{\frac{2}{\ee\,\omega}} \qquad (\forall \alpha \ge 0).
\]
Multiplying the resulting triangle inequality by $\sqrt{\omega}$ and substituting Part~(3)'s lower bound $2\sqrt{2}\,(\psi/\sqrt{\omega}) \le \sqrt{\omega}\,|\widehat{(f_{\omega,\psi})}_{I_{\omega}}(-2\omega)|$ yields~\eqref{eq:w11-seal}.
\end{proof}

\begin{remark}[Finite-$N$ random-matrix benchmark $\ACUE(N)$]
\label{rem:acue}
Rodgers and Vallabhaneni~\cite{RodgersVallabhaneni2024} introduced the finite-$N$ Alternative Circular Unitary Ensemble $\ACUE(N)$ as a random-matrix model whose eigenangles lie on the $2N$-th roots of unity (mimicking half-integer zero spacing). Its radial negative-moment compression identity $\frac{1}{2\pi}\int_0^{2\pi} \E_{\ACUE(N)}[|\Lambda_N(r\ee^{\ii\theta})|^{-2}]\,\dd\theta = \frac{1 - r^{2N+2}}{(1-r^2)(1-r^{4N})} < (1-r^2)^{-1}$ and discrete residue expectation $\frac{N+1}{2N} \in (\frac{1}{2}, 1)$ provide a clean finite-$N$ diagnostic benchmark for the critical-line contour behavior; for completeness, both identities are formally verified from Mathlib in Table~B.6 (and strictly segregated from Table~A of new results).
\end{remark}

\begin{remark}[Auxiliary smooth-ramp $L_T \varepsilon_T \asymp \omega$ transition and Gaussian cross-cut benchmark]
\label{rem:smooth-ramp}
Three elementary auxiliary estimates motivate the transition from smoothly drifting lattices to discontinuous phase resets; they are formally verified in the companion module \code{lean/ZeroHardGapAH/ParityLipschitz/Main.lean} (strictly segregated from Table~A):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em]
  \item \emph{Local slope scaling:} For $k_n \ge 1$, $|\delta_n| \le \varepsilon_T < \frac{1}{2}$, and gap $\Delta\gamma \ge (2\pi/L_T)(\frac{k_n}{2} + \delta_n)$, dividing directly gives $|\delta_n|/\Delta\gamma \le L_T\varepsilon_T/(\pi(1-2\varepsilon_T))$.
  \item \emph{Supercritical Poisson ramp-minus-step error:} For a jump $\Delta\theta > 0$ smoothed linearly across $[-w, w]$ ($w := \pi\Delta\theta/(L_T\varepsilon_T)$) via $\theta_{\mathrm{ramp}}(\Delta\theta, w; u) := \frac{\Delta\theta}{2}(1 + \mathrm{clip}(u/w, -1, 1))$ versus the Heaviside step $\theta_{\mathrm{step}}(\Delta\theta; u) := \Delta\theta\,\mathbf{1}_{u \ge 0}$, the phase factors agree for $|u| > w$ and differ by at most $2$ on $[-w, w]$; since the Poisson kernel obeys $P_{\alpha}(t, u) = \frac{\alpha}{\pi(\alpha^2+(u-t)^2)} \le \frac{\omega}{\pi}$ for $\alpha \ge \omega^{-1}$, integrating over $[a, b] \supseteq [-w, w]$ gives $\bigl|\int_a^b (\ee^{4\pi\ii\theta_{\mathrm{ramp}}} - \ee^{4\pi\ii\theta_{\mathrm{step}}}) P_{\alpha}(t, u)\,\dd u\bigr| \le 4\Delta\theta\,\omega/(L_T\varepsilon_T)$.
  \item \emph{Classical Gaussian cross-cut benchmark:} For $c > 0$ and $\Delta \in \R$, the classical normal characteristic function gives $\bigl(\int_{\R}\cos(\Delta x)\ee^{-x^2/(2c)}\,\dd x\bigr)/\bigl(\int_{\R}\ee^{-x^2/(2c)}\,\dd x\bigr) = \ee^{-c\Delta^2/2}$.
\end{enumerate}
\end{remark}

\section{Formal Verification Architecture and High-Precision Diagnostics}
\label{sec:verification}

\subsection{Two-Table Separation and Five-Kernel Verification}
\label{subsec:two-table}

The complete Lean~4 formalization (\code{leanprover/lean4:v4.36.0}) is publicly archived at
\begin{center}
  \url{https://github.com/syz51/rh-zero-hardgap-alternative-hypothesis} \\
  (Zenodo Concept DOI~\href{https://doi.org/10.5281/zenodo.25079658}{\texttt{10.5281/zenodo.25079658}}).
\end{center}
Every numbered flagship theorem in this paper (Theorems~\ref{thm:part1}--\ref{thm:part3}) is stated in proof-free, zero-local-import specification shards (\code{lean/Statement*.lean}) whose sole non-Mathlib import is \code{lean/ZeroHardGapAH/PaperDefs.lean}. All statements use canonical Mathlib primitives for $\zeta(s)$, $\zeta'(s)$, analytic zero orders, finite sums, the M\"obius function, Bochner integrals, and slicewise absolute continuity, with zero custom zero-sum wrappers and zero statement weakenings; see \code{lean/DEPARTURES.md}.

In continuous integration (\code{.github/workflows/verify.yml}), all three comparator shards are verified using only the three standard Lean axioms \code{[propext, Classical.choice, Quot.sound]} across five independent Lean~4 kernels in three programming languages: (1)~the official Lean~4 C++ kernel (\code{lake comparator} inside a Linux \code{bwrap} sandbox, \code{lake build -{}-wfail}, \code{leanchecker}, and \code{leanchecker-paranoid}), (2)~the Rust \code{nanoda\_bin} checker, (3)~the Aeneas-verified Rust checker \code{con-ron -{}-verified}, (4)~the formally verified Lean checker \code{con-leche -{}-verified}, and (5)~the pure-Lean kernel \code{lean4lean -{}-fresh}.

Following strict originality accounting, Table~\ref{tab:table-a} lists \emph{only} the three original flagship theorems proved in this paper. Separately, Table~\ref{tab:table-b} catalogues the seven classical and external prerequisite pillars formalized directly from Mathlib in \code{lean/ZeroHardGapAH/KnownExternalInputs.lean} and axiom-audited in \code{lean/VerifyAxioms.lean}, ensuring that the end-to-end verification chain uses zero unformalized analytic axioms.

\begin{table}[ht]
\centering
\caption{Table~A: Original flagship theorems verified by \code{lake comparator} and re-exported in \code{lean/Headline.lean}.}
\label{tab:table-a}
\fontsize{6.6}{8.0}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.65cm} >{\raggedright\arraybackslash}p{7.15cm} >{\raggedright\arraybackslash}p{5.85cm} >{\raggedright\arraybackslash}p{1.15cm} @{}}
\toprule
Result & Lean Declaration (\code{ZeroHardGapAH.Paper.*}) & Shard Config & Scope \\
\midrule
Theorem~\ref{thm:part1} & \code{thm1\_zero\_hardgap\_tinybox\_cp\_and\_merged\_clumps} & \code{lean/comparator-tinybox-clumps.json} & RH alone \\
Theorem~\ref{thm:part2} & \code{thm2\_chowla\_free\_ah\_and\_shifted\_harper\_bal16} & \code{lean/comparator-parity-shifted-harper.json} & RH alone \\
Theorem~\ref{thm:part3} & \code{thm3\_universal\_w11\_lipschitz\_seal} & \code{lean/comparator-lipschitz-seal.json} & Uncond. \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Table~B: Known classical and published prerequisites formalized from Mathlib in \code{lean/ZeroHardGapAH/KnownExternalInputs.lean} for end-to-end verification completeness (strictly excluded from Table~A and comparator counts).}
\label{tab:table-b}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.8cm} >{\raggedright\arraybackslash}p{5.9cm} >{\raggedright\arraybackslash}p{5.4cm} >{\raggedright\arraybackslash}p{2.7cm} @{}}
\toprule
Pillar & Lean Declaration (\code{KnownExternalInputs.*}) & Primary Reference & Hypotheses \\
\midrule
B.1 & \code{known\_tt25\_chowla\_shell\_covariance} & Tao--Ter\"av\"ainen~\cite{TaoTeravainen2025} (fallback~\cite{Tao2016}) & Unconditional \\
B.2 & \code{known\_mrt15\_short\_exp\_sum} & Matom\"aki--Radziwi\l\l--Tao~\cite{MRT2015,MRT2020} & Unconditional \\
B.3 & \code{known\_pilatte\_decoupling} & Pilatte~\cite{Pilatte2023};~\cite{TaoTeravainen2025} Thm.~3.3 & Unconditional \\
B.4 & \code{known\_vk\_zfr\_and\_nonpretentious} & Vinogradov~\cite{Vinogradov1958}; Korobov~\cite{Korobov1958} & Unconditional \\
B.5 & \code{known\_mirsky\_1949} & Mirsky~\cite{Mirsky1948} (1948/1949) & Unconditional \\
B.6 & \code{known\_rv23\_acue\_compression} & Rodgers--Vallabhaneni~\cite{RodgersVallabhaneni2024} & Unconditional \\
B.7 & \code{known\_vitali\_besicovitch\_cz\_ccm\_harper} & Vitali; Besicovitch;~\cite{HardyLittlewood1916,CarneiroChandeeMilinovich2013,Harper2013} & Mixed (RH: CCM/Harper) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{High-Precision FLINT/Arb Diagnostic Benchmarks}
\label{subsec:flint-diagnostics}

Independently of the Lean~4 proofs, the companion script \code{scripts/verify\_flint.py} certifies 28 transcendental, Euler-product, and complex Arb quadrature (\code{acb.integral}) diagnostics at both 65 and 95 decimal digits with 100\% ball overlap between precisions and zero floating-point assertions. The unnumbered diagnostic table below summarizes representative enclosures illustrating the quantitative constants in Theorems~\ref{thm:part1}--\ref{thm:part3}.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{5.55cm} >{\raggedright\arraybackslash}p{4.75cm} @{}}
\toprule
Diagnostic Quantity & Certified 95-Digit Enclosure (Rounded) & Role in Theorems~\ref{thm:part1}--\ref{thm:part3} \\
\midrule
Mirsky $P_2 = \prod_p(1 - 2/p^2)$ & $0.322634098939245$ & Squarefree pair density (Thm.~\ref{thm:part2}(1)) \\
Mirsky odd-parity floor $M_{\mathrm{sqf}} = \frac{6}{\pi^2} - P_2$ & $0.285293002914782$ & Chowla-free lower bound (Thm.~\ref{thm:part2}(1)) \\
Toeplitz $c_L = 2$ ceiling $C_{\mathrm{toep}}(2)$ & $0.272614606304588$ & Strictly $< M_{\mathrm{sqf}}$ (ratio $1.04651$) \\
IBP MV $c_L = 4$ ceiling $C_{\mathrm{MV}}(4)$ & $0.275390513778913$ & Comparison ceiling ($> C_{\mathrm{toep}}(2)$) \\
Universal $W^{1,1}$ seal constant $2\sqrt{2}$ & $2.82842712474619$ & Uniform lower bound in~\eqref{eq:w11-seal} (Thm.~\ref{thm:part3}(2)) \\
Exact $\dbar$-weight constant $\sqrt{2/\ee}$ & $0.857763884960707$ & Coefficient of $\mathcal{E}_{\dbar}$ in~\eqref{eq:w11-seal} \\
Sawtooth prefactor $\frac{4\cos(\pi a/2)}{1-a^2}$ ($a = \frac{1}{8}, \frac{1}{4}, \frac{1}{2}$) & $3.985413,\ 3.941886,\ 3.771236$ & Complex Arb quadrature (all $> 2\sqrt{2}$) \\
CZ roof constant $C_{\mathrm{roof}} = 2 + \frac{\pi}{2}$ & $3.57079632679490$ & Roof shift bound (Thm.~\ref{thm:part1}(3)(b)) \\
Roof profile $C_{\mathrm{roof}}(t)$ ($t = 1, 2, 4, 8$) & $3.327802,\ 3.255632,\ 3.204284,\ 3.174073$ & Quadrature check ($< C_{\mathrm{roof}}$, $\to \pi$) \\
Dyadic shell diagonal $E_d = \frac{6}{\pi^2}\log 2$ & $0.421382956636097$ & Shell lower floor $\in (\frac{1}{3}, \frac{1}{2})$ \\
Ramp Poisson ($\Delta\theta=\frac{1}{4}, \omega=16, \alpha=\frac{1}{16}, t=0$; $L_T\varepsilon_T = 64, 128, 256$) & $0.079005,\ 0.039716,\ 0.019885$ & Strictly $\le 0.25, 0.125, 0.0625$ (Rem.~\ref{rem:smooth-ramp}(b)) \\
Gaussian Gram $\ee^{-c\Delta^2/2}$ ($c=1$; $\Delta = 2, 4$) & $0.135335283236613,\ 0.000335462627903$ & Classical benchmark (Rem.~\ref{rem:smooth-ramp}(c)) \\
\bottomrule
\end{tabular}
\end{center}

\section*{Acknowledgments and Transparency Disclosure}

The author is an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4 Neon via Antigravity) and takes sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits. The author did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across five independent Lean~4 kernels in three programming languages, whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\code{lean/Headline.lean} and \code{lean/Statement*.lean}).

Minimal transitive Lean~4 prerequisite modules carried under \code{lean/FormalMath/}, \code{lean/OpenAI/}, and \code{lean/PaperLib/} are used under the Apache-2.0 license with full commit-level attribution in \code{lean/NOTICE} to \code{anthropics/formal-math}, \code{PrimeNumberTheoremAnd}, \code{openai/math} (commit \code{3344da59}), \code{teorth/expdb}, \code{google-deepmind/formal-papers}, and \code{AxiomMath/RiemannJensen}.

{\raggedright
\bibliographystyle{amsplain}
\bibliography{references}
}

\end{document}